\pdfoutput=1
\documentclass[11pt]{amsart}

\usepackage{comment}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{mathtools}   
\usepackage[alphabetic]{amsrefs}
\usepackage{csquotes}
\usepackage{footmisc}
\usepackage{xpatch}
\usepackage{longtable}
\usepackage[all,cmtip]{xy}
\usepackage{fancyhdr}
\usepackage[normalem]{ulem}

\usepackage{graphicx}
\usepackage{hyperref}

\usepackage{tikz-cd}
\usepackage{tikz}
\usepackage{pifont}

\usepackage{stmaryrd}
\usepackage[T1]{fontenc}
\usepackage[outline]{contour}
\usepackage{xcolor}
\usepackage{etoolbox}
\usepackage{array}
\usepackage{lipsum}

\usepackage{enumitem}

\usepackage{parskip}

\setlist[enumerate,1]{label={(\alph*)}}

\makeatletter
\DeclareFontEncoding{LS2}{}{\@noaccents}
\makeatother
\DeclareFontSubstitution{LS2}{stix}{m}{n}
\DeclareSymbolFont{largesymbolsstix}{LS2}{stixex}{m}{n}
\DeclareMathDelimiter{\lbrbrak}{\mathopen}{largesymbolsstix}{"EE}{largesymbolsstix}{"14}
\DeclareMathDelimiter{\rbrbrak}{\mathclose}{largesymbolsstix}{"EF}{largesymbolsstix}{"15}

\newcommand{\genlegendre}[4]{%
  \genfrac{(}{)}{}{#1}{#3}{#4}%
  \if\relax\detokenize{#2}\relax\else_{\!#2}\fi
}

\newcommand{\WIP}[1]{\scalebox{#1}{\begin{tikzpicture}[limb/.style={line cap=round,line width=1.5mm,line join=bevel}]
\draw[line width=2mm,rounded corners,fill=yellow] (-2,0) -- (0,-2) -- (2,0) -- (0,2) -- cycle;
\fill (1.5mm,7mm) circle (1.5mm);
\fill(0,-7.5mm) -- ++(10mm,0mm) -- ++(120:2mm)--++(100:1mm)--++(150:2mm) arc (70:170:2.5mm and 1mm);
\draw[limb] (-7.5mm,-6.5mm)--++(70:4mm)--++(85:4mm) coordinate(a)--++(-45:5mm)--(-2.5mm,-6.5mm);
\fill[rotate around={45:(a)}] ([shift={(-0.5mm,0.55mm)}]a) --++(0mm,-3mm)--++
        (7mm,-0.5mm)coordinate(b)--++(0mm,4mm)coordinate(c)--cycle;
\draw[limb] ([shift={(-0.6mm,-0.4mm)}]b) --++(-120:5mm) ([shift={(-0.5mm,-0.5mm)}]c) --++
        (-3mm,0mm)--++(-100:3mm)coordinate (d);
\draw[ultra thick] (d) -- ++(-45:1.25cm);
\end{tikzpicture}}}

\robustify{\WIP}

\definecolor{cec1d24}{RGB}{236,29,36}
\definecolor{cffffff}{RGB}{255,255,255}

\renewcommand{\b}[1]{\textbf{\textit{#1}}}

\newcommand{\bH}{\mathbb{H}}

\newcommand{\bQ}{\mathbb{Q}}
\newcommand{\bR}{\mathbb{R}}

\newcommand{\bZ}{\mathbb{Z}}

\newcommand{\cK}{\mathcal{K}}

\newcommand{\cX}{\mathcal{X}}

\newcommand{\GL}{{\operatorname{GL}}}
\newcommand{\SL}{{\operatorname{SL}}}
\newcommand{\PSL}{\operatorname{PSL}}

\newcommand{\Stab}{\operatorname{Stab}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\prim}{\text{prim}}

\usepackage{lmodern,mathrsfs,microtype}
\usepackage[margin=1.05in]{geometry}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,
  pdftitle={Almost all Markoff numbers are unique},
  pdfauthor={William Y. Chen}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\area}{\operatorname{area}}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\arcosh}{arcosh}

\newcommand{\sect}{\mathcal S}
\newcommand{\ball}{\mathbb B}
\renewcommand{\angle}{\measuredangle}

\title[Almost all Markoff numbers are unique]{Almost all Markoff numbers are unique}
\date{October 14, 2026}
\author{William Y. Chen}
\begin{document}
\begin{abstract}
A Markoff number is the largest coordinate of a positive integer solution of
$a^2+b^2+c^2=3abc$. Frobenius conjectured in 1913 that every Markoff number
is the largest coordinate of exactly one such solution with $a\le b\le c$.
We prove that the conjecture holds for almost all Markoff numbers: the
proportion of exceptions among the Markoff numbers up to $X$ tends to $0$
as $X\to\infty$.

Two such solutions with the same largest coordinate give simple closed
geodesics of equal length on the modular torus, that is, primitive homology
classes $v,w$ with equal values $N(v)=N(w)$ of the McShane--Rivin stable
norm $N$. Estimates for the boundary of the unit ball of $N$ reduce the
problem, up to an arbitrarily small proportion, to the equations
$N(Gv)=N(v)$ for finitely many rational linear maps $G$. For each $G$ that
is not a symmetry of the torus, we use a zero-one law for the
$3$-adic analytic dynamics of the mapping class group on the Markoff
surface to show that the solutions $v$ have density zero.
\end{abstract}
\maketitle
\markboth{\MakeUppercase{Almost all Markoff numbers are unique}}{\MakeUppercase{Almost all Markoff numbers are unique}}
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{Markoff numbers and the uniqueness conjecture}
A \emph{Markoff triple} is a solution $(a,b,c)$ in positive integers of the
Markoff equation
\begin{equation}\label{eq:markoff}
 a^2+b^2+c^2=3abc ,
\end{equation}
and a \emph{Markoff number} is a coordinate of a Markoff triple, or
equivalently, by the tree structure recalled below, the largest coordinate
of some Markoff triple. The first few
Markoff numbers are $1,2,5,13,29,34,89,169,194,233,433,610,985$.

Markoff introduced the equation in his work on indefinite binary quadratic
forms \cites{Markoff1879,Markoff1880}. Below $3$, which is its first
accumulation point, the Markoff spectrum of these forms consists exactly
of the numbers $\sqrt{9-4/m^2}$ with $m$ a Markoff number, and so does
the Lagrange spectrum of Diophantine approximation of irrational numbers.
The forms attaining these values are parametrized by the Markoff triples.

The Markoff equation is preserved by the permutations of the coordinates
and by the \emph{Vieta involution} $(a,b,c)\mapsto(a,b,3ab-c)$, which
replaces $c$ by the other root of \eqref{eq:markoff} viewed as a quadratic
equation in $c$. Every Markoff triple arises from $(1,1,1)$ by these
moves. The sorted triples $a\le b\le c$ other than $(1,1,1)$ and
$(1,1,2)$ form a binary tree rooted at $(1,2,5)$, in which each triple
$(a,b,c)$ has the two children $(a,c,3ac-b)$ and $(b,c,3bc-a)$; see
Cassels~\cite{Cassels}*{Chapter II} or Aigner~\cite{Aigner}.

Frobenius~\cite{Frobenius} asked in 1913 whether a Markoff triple is
determined by its largest coordinate.

\begin{quote}
\textbf{Uniqueness conjecture.} If $(a,b,c)$ and $(a',b',c)$ are Markoff
triples with $a\le b\le c$ and $a'\le b'\le c$, then $(a,b)=(a',b')$.
\end{quote}

A Markoff number $c$ for which the conclusion holds is called \emph{unique}.
The conjecture has been verified numerically for all Markoff numbers below
$10^{140}$ (Baragar~\cite{Baragar}*{\S4}, extending the search of
Borosh~\cite{Borosh} up to $10^{105}$; see \cite{Aigner} for the
history),\footnote{Perling~\cite{Perling}*{Appendix F} reports a computer
check of all Markoff numbers below $10^{15000}$.}
and it is known for Markoff numbers of special arithmetic shapes:

Button proved uniqueness when $c$ is a prime~\cite{Button}, and
Schmutz~\cite{Schmutz} and Button~\cite{Button2001} when $c$ is a prime
power. Lang and Tan~\cite{LangTan} gave a short geometric proof of the
prime power case, and Srinivasan~\cite{Srinivasan} an elementary proof
when $c$ is an odd prime power or twice an odd prime power.
Baragar~\cite{Baragar} proved uniqueness when $c$, $3c-2$ or $3c+2$ is a
prime, twice a prime or four times a prime, and Zhang~\cite{Zhang} when
$3c+2$ or $3c-2$ is a prime power, four times a prime power or eight times
a prime power. Srinivasan also gave, for odd $c$, a sufficient condition
in terms of ambiguous classes of forms of discriminant $9c^2-4$. All these
results
establish uniqueness under arithmetic conditions on the factorization of
$c$ or of $9c^2-4=(3c-2)(3c+2)$. Tao and Yang~\cite{TaoYang} proved
unconditionally a consequence of the conjecture: the Markoff equation is
not partition regular.

Bourgain, Gamburd and Sarnak \cites{BGS,BGS2} showed that almost all Markoff
numbers, counted with multiplicity, are composite. More precisely, for every
$\nu$, the proportion of sorted Markoff triples $(a,b,c)$ with $c\le X$ for
which $c$ has at most $\nu$ distinct prime factors tends to $0$ as
$X\to\infty$ \cite{BGS2}*{Theorem 19}.

The Markoff numbers are sparse. Zagier~\cite{Zagier} proved that the number
of sorted Markoff triples with largest coordinate at most $X$ is
\[
 C_0\,\log^2(3X)+O\bigl(\log X\,(\log\log X)^2\bigr),\qquad
 C_0=0.1807\ldots .
\]
Gamburd, Magee and Ronan~\cite{GMR}*{Theorem 3} extended such asymptotic
counts to the Markoff--Hurwitz varieties
$x_1^2+\dots+x_n^2=ax_1\cdots x_n+k$ with $n\ge3$.
The uniqueness conjecture would imply that the number of Markoff numbers
up to $X$ equals this count of triples for every $X$. In this paper we
prove the asymptotic consequence: the two counting functions have the same
leading asymptotic.

\subsection{The main result}
For $X\ge1$ let
\begin{align*}
 T(X)&=\#\{(a,b,c)\in\bZ_{>0}^3:\ a\le b\le c\le X,\ a^2+b^2+c^2=3abc\},\\
 D(X)&=\#\{c\le X:\ c\text{ is a Markoff number}\},\\
 D_2(X)&=\#\{c\le X:\ c\text{ is the largest coordinate of at least two
          sorted Markoff triples}\}.
\end{align*}
Thus $T(X)\ge D(X)$, with equality for all $X$ if and only if the uniqueness
conjecture holds, and $D_2(X)$ counts the non-unique Markoff numbers up to
$X$.

\begin{theorem}\label{thm:main}
As $X\to\infty$,
\[
 T(X)-D(X)=o\bigl(\log^2X\bigr)
 \qquad\text{and consequently}\qquad
 \frac{D_2(X)}{D(X)}\longrightarrow0 .
\]
\end{theorem}

In words: the proportion of non-unique Markoff numbers among all Markoff
numbers up to $X$ tends to zero, and the number of Markoff numbers up to $X$
is asymptotic to $C_0\log^2(3X)$ with Zagier's constant $C_0$. The proof
gives no rate of decay for $D_2(X)/D(X)$; 
the uniqueness conjecture is the statement that $D_2(X)=0$ for all $X$.

By Theorem~\ref{thm:main}, $T(X)\sim D(X)$, so the theorem of Bourgain,
Gamburd and Sarnak quoted above holds also for Markoff numbers counted
without multiplicity: for every $\nu$, the Markoff numbers with at most
$\nu$ distinct prime factors form a set of density zero among all Markoff
numbers. This applies in particular to the prime powers and twice prime
powers covered by the criteria of Button, Schmutz and Srinivasan.

\subsection{The geometric picture}\label{sec:intro-geometry}
The proof uses the interpretation of Markoff numbers through hyperbolic
geometry, which goes back to Cohn~\cites{Cohn1955,Cohn1971} and was developed
by Series~\cite{Series}. Let $\Gamma'$ be the commutator subgroup of
$\PSL_2(\bZ)$. It is free of rank two and of index six, and the quotient
$\mathbb T=\bH/\Gamma'$ of the upper half-plane is a once-punctured torus,
the \emph{modular torus} with a hyperbolic metric. Its fundamental group is the free group $F_2$,
and a primitive element of $F_2$ (a member of some free basis) determines,
up to conjugacy and inversion, a simple closed geodesic on
$\mathbb T$~\cite{MR}*{Facts 2.2, 2.3 and Lemmas 2.4, 2.5}
and a primitive\footnote{A vector of $\bZ^2$ is \emph{primitive} if it is
nonzero and its coordinates are coprime, that is, if it belongs to a basis
of $\bZ^2$. The vector determined by a primitive element of $F_2$ is its
homology class, which is primitive because the abelianization
$F_2\to H_1(\mathbb T,\bZ)$ maps free bases to bases.}
vector $v=(p,q)\in\bZ^2$ of the homology group
$H_1(\mathbb T,\bZ)\cong\bZ^2$, defined up to sign.

Cohn observed that the
traces of the hyperbolic elements of $\Gamma'$ representing simple closed
geodesics are exactly the numbers $3m$ with $m$ a Markoff number, and that
the simple closed geodesics represented by the two elements of a free basis
and by their product have traces $(3a,3b,3c)$ with $(a,b,c)$ a Markoff
triple.

In \S\ref{sec:dictionary} we make this dictionary precise in the form
we need. We write $m(v)$ for the Markoff number attached to a primitive
vector $v$, the \emph{label} of $v$, so that the corresponding geodesic has
length
\begin{equation}\label{eq:length}
 N(v)=2\arcosh\bigl(3m(v)/2\bigr).
\end{equation}
Let $\sect=\{(p,q)\in\bR^2:\ 0\le2p\le q\}$, the closed sector of vectors
of slope $p/q$ between $0$ and $1/2$. The isometry group of $\mathbb T$
acts on $H_1(\mathbb T,\bZ)\cong\bZ^2$, and hence linearly on $\bR^2$,
through a dihedral group $\cK$ of order twelve (\S\ref{sec:rigidity}).
The sector $\sect$ is a fundamental domain for the action on $\bR^2$, and
every $\cK$-orbit of primitive vectors meets $\sect$ in exactly one vector.
The sorted Markoff triples correspond
bijectively to the primitive vectors of $\sect$, and under this bijection
the largest coordinate of a triple is the label of the vector
(Lemma~\ref{lem:dictionary}).

Consequently, the uniqueness conjecture is equivalent to the statement that
two simple closed geodesics of the modular torus of the same length differ
by an isometry. Theorem~\ref{thm:main} says that the number of simple
closed geodesics of length $\le L$, counted modulo isometry, exceeds the
number of distinct lengths $\le L$ by only $o(L^2)$. In particular, the
exceptional lengths, those attained by two geodesics that are related by
no isometry, form a set of density zero among all lengths. McShane and
Parlier~\cite{McShaneParlier}*{\S7} study this geometric form of the
conjecture through the loci in Teichm\"uller space where two simple closed
geodesics have equal length, and Fisac~\cite{Fisac} restates the
conjecture combinatorially by describing the simple length spectrum of
$\mathbb T$ explicitly.

McShane and Rivin~\cites{MR,MRcr} proved that the length function
$v\mapsto N(v)$ on primitive vectors extends to a norm $N$ on $\bR^2$, the
\emph{stable norm} of $\mathbb T$, whose unit ball $\ball$ is strictly
convex. The number of primitive vectors $v$ with $N(v)\le L$, that is, of
primitive lattice points in $L\ball$, is then asymptotic to
$\area(\ball)L^2/\zeta(2)$ \cite{MR}*{Theorem 0.1 and \S5}; the constant
comes from M\"obius inversion, as in the proof of
Lemma~\ref{lem:dictionary}(d).
Hence the number of simple closed
geodesics of length at most $L$, each corresponding to a pair $\pm v$, is
asymptotic to $\area(\ball)L^2/(2\zeta(2))$.

In this language Theorem~\ref{thm:main} says that, among the primitive vectors
$v\in\sect$ with $N(v)\le L$, whose number is asymptotic to a constant times
$L^2$, all but $o(L^2)$ have a norm $N(v)$
shared by no other primitive vector of $\sect$.

The boundary of $\ball$ has a corner at every rational direction, with
exterior angle decaying exponentially in the height $\max(|p|,|q|)$ of the
primitive vector $(p,q)$ in that direction, and it is differentiable at
every irrational direction. McShane and Rivin stated both facts, with a
sketch of proof \cite{MRcr}*{Theorem 2.1}. Sorrentino and
Veselov~\cite{SorrentinoVeselov}*{Theorem 2} proved that $\partial\ball$ is
differentiable exactly at the irrational directions, in terms of a convex
function introduced by Fock~\cite{Fock}*{\S7.3} that parametrizes an arc of
$\partial\ball$. Doan, Li and Nguyen~\cite{DLN}*{Theorem 1.2} proved that
the exterior angle at a primitive vector $v=(p,q)$ lies between two
constant multiples of $\max(|p|,|q|)\,e^{-N(v)}$. For closed surfaces, the
unit ball of the stable norm near rational directions was described by
Massart~\cite{Massart}.

The two one-sided slopes at each corner, equivalently the one-sided
derivatives of Fock's function at rational points, were computed by
Hines~\cite{Hines} and Gaster~\cite{Gaster}*{Propositions 1.8 and 1.10},
answering a question of Sorrentino and
Veselov~\cite{SorrentinoVeselov}*{\S5}. Spalding and
Veselov~\cite{SpaldingVeselov}*{\S7} relate Fock's function to the growth
of Markoff numbers along the paths of the tree, and
O'Sullivan~\cite{OSullivan} extends the function and its one-sided
derivatives to the equations $x^2+y^2+z^2-xyz=D$ for all real $D$.
Proposition~\ref{prop:turn}(a) below gives the size of each corner in
closed form; Doan, Li and Nguyen~\cite{DLN} obtain the same formula
(Remark~\ref{rem:corners}).

Doan, Li and Nguyen~\cite{DLN} also analyzed the local geometry at
irrational directions, and used estimates on the turning of the normal of
$\partial\ball$ to show that at most $C(\log\log 3m)^2$ simple closed
geodesics have length $2\arcosh(3m/2)$; hence each Markoff number $m$ is
the largest coordinate of at most $C(\log\log 3m)^2$ sorted triples. We use
an estimate of the same nature, Proposition~\ref{prop:turn}, to
confine all but $o(L^2)$ of the pairs of lattice points of norm at most
$L$ at which $N$ takes equal values, outside a sparse set of directions,
to the graphs of $(\log L)^{O(1)}$ rational linear maps (Stage 1 in
\S\ref{sec:intro-strategy}).

Since $m(v)$ increases with $N(v)$, the stable norm also orders the
Markoff numbers. Aigner's three conjectures on this ordering~\cite{Aigner}
were proved by Rabideau and Schiffler~\cite{RabideauSchiffler} (fixed
numerator) and, independently, by Lagisquet, Pelantov\'a, Tavenas and
Vuillon~\cite{LPTV} and by Lee, Li, Rabideau and Schiffler~\cite{LLRS}
(fixed denominator and fixed sum). McShane~\cite{McShaneAigner} derived all
three from the convexity of $N$, and Gaster~\cite{Gaster} determined the
slopes of the lines along which the ordering is monotone.

\subsection{Strategy of the proof}\label{sec:intro-strategy}
Throughout, $L$ is a large length; in Stages 1 and 3 below, all lattice
points $v$ considered lie in the sector $\sect$ and satisfy $N(v)\le L$. A \emph{collision pair} is an
ordered pair $(v,w)$ of distinct primitive vectors in $\sect$ with
$N(v)=N(w)\le L$.
Theorem~\ref{thm:main} follows (\S\ref{sec:proof-main})
once we show
that for every $\varepsilon>0$ and all large $L$, the primitive vectors of
$\sect$ with $N\le L$ can be partitioned into at most $\varepsilon L^2$
\emph{deleted} vectors and a set of \emph{retained} vectors among which
there are at most $\varepsilon L^2$ collision pairs. The deleted
set is determined by the geometry of the unit ball alone: it consists of
the lattice points on finitely many rays and in a sparse set of angular
sectors. The argument
has three stages.

\subsubsection*{Stage 1: collision pairs lie on rational graphs}
Let $u,v$ be \emph{Farey neighbours}, that is, primitive vectors with
$|\det(u,v)|=1$. The vectors $u$, $v$ and $u+v$ carry the three labels of a
Markoff triple, and the Vieta involution of the triple becomes the recurrence
\begin{equation}\label{eq:intro-recurrence}
 m(u+v)+m(u-v)=3\,m(u)\,m(v).
\end{equation}

In \S\ref{sec:geometry} we exploit this recurrence to describe the
boundary of $\ball$ between two consecutive rays of the \emph{Farey fan
of level $H$}, the set of rays from the origin through the primitive
vectors of height $\max(|p|,|q|)\le H$.
On each open sector of this fan the
supporting lines of $\ball$ vary by at most $Ce^{-\kappa H}$, while at the
rays themselves $\partial\ball$ has corners of exterior angle at least
$ce^{-CH}$ (Proposition~\ref{prop:turn}).

The decay comes from the label of
the \emph{mediant} $u+v$ of the two boundary vectors $u,v$ of such a
sector. Substituting $m(u)$ and $m(v)$ for the first two variables of the
Markoff equation \eqref{eq:markoff} leaves a quadratic equation in the
third. Its roots are $m(u+v)$ and, by the recurrence
\eqref{eq:intro-recurrence}, $m(u-v)$, and the mediant carries the
\emph{larger} one. By the length formula \eqref{eq:length},
$3m(w)=2\cosh(N(w)/2)$ for every primitive vector $w$, so the formula for
the larger root gives
\[
 3m(u+v)=2\cosh\bigl((N(u)+N(v))/2\bigr)+O\bigl(e^{-(N(u)+N(v))/2}\bigr).
\]
Hence $N(u+v)=N(u)+N(v)+O(e^{-N(u)-N(v)})$: up to an exponentially small
error, the norm is additive across the sector. This near additivity is what
makes $\partial\ball$ nearly flat there.

Fix a pair of sectors $\Sigma,\Sigma'$ of the fan of level
$H\asymp\log L$. Let $\lambda,\lambda'$ be supporting functionals of $N$ at
points of $\Sigma,\Sigma'$, that is, linear forms $\le N$ that agree with $N$
at these points (\S\ref{sec:supports}), and let
$\ell=(\lambda,-\lambda')$ be the corresponding linear form on $\bR^4$. For a collision pair
$(v,w)\in\Sigma\times\Sigma'$, its \emph{collision vector}
$(v,w)\in\bZ^4$ satisfies $|\ell(v,w)|\le CLe^{-\kappa H}$, an
exponentially small quantity. Four linearly independent collision vectors
in $\Sigma\times\Sigma'$ would have an integer determinant of absolute
value at least $1$, whereas expanding the determinant along $\ell$ bounds
it by $CL^4e^{-\kappa H}<1$ once the constant in $H\asymp\log L$ is large.

If instead the collision vectors span a hyperplane $W\subset\bR^4$, then
its primitive integral normal $(\alpha,\beta)\in\bZ^2\times\bZ^2$ has size
$O(L^3)$, and since $\ell$ is nearly zero on $W$, this normal is nearly
parallel to $\ell$. Hence the supporting functionals of $N$ at points of
$\Sigma'$ are nearly parallel to the integral form $\beta$. To rule this
out, we excise beforehand the sectors containing the contact points of the
integral forms of size $O(L^3)$, the points of $\partial\ball$ at which
such a form attains its maximum on $\ball$. These contact points lie on
$O(\log^2L)$ rays (Lemma~\ref{lem:contacts}). In each remaining sector,
the corners of $\partial\ball$ at the two boundary rays keep the supporting
functionals away from every such form, by an angle that is exponentially
small but larger than the one forced by $W$ once $\Sigma,\Sigma'$ are
taken from a finer fan than the excised sectors
(Lemma~\ref{lem:excision}).

The outcome (Lemma~\ref{lem:ranktwo})
is that, after deleting $O(L^2/A_0)$ lattice points for a large parameter
$A_0$, the collision vectors of the remaining collision pairs in every
sector pair span a subspace of $\bR^4$ of dimension at most two, so that, apart from negligible degenerate cases,
they satisfy $w=Gv$ for a single matrix $G=G_{\Sigma,\Sigma'}\in\GL_2(\bQ)$.

We call $\{(v,Gv)\}$ the \emph{graph} of $G$, and we measure the complexity
of $G$ by the index $I(G)$, the maximum of the indices in $\bZ^2$ of the
lattice $\bZ^2\cap G^{-1}\bZ^2$ and of its image under $G$, and by its
entry height $h(G)$, the largest absolute value of its entries. Two
elementary lemmas (Lemmas~\ref{lem:indices} and \ref{lem:height})
show that graphs of index larger than $(\log L)^5$, or of entry height
larger than $10(1+|\det G|)$, carry only $o_{A_0}(L^2)$ collision pairs in total.

\subsubsection*{Stage 2: a fixed rational map produces few equalities}
Stage 1 leaves a family of rational matrices $G\notin\cK$ with
$I(G)\le(\log L)^5$ and $h(G)\le10(1+|\det G|)$, and it remains to count
the primitive $v$ with $Gv$ primitive and $N(Gv)=N(v)\le L$ on each graph.
For a single fixed $G$ we prove in \S\ref{sec:fixed} that there are
only $o_G(L^2)$ such $v$ (Proposition~\ref{prop:fixed}). This is the
arithmetic heart of the paper, and it is where the specific structure of
the Markoff equation enters.

The equation $N(Gv)=N(v)$ is equivalent to $m(Gv)=m(v)$ by the
length formula \eqref{eq:length}. We work on the set
\[
 \cX=\{(a,b,c)\in(\bZ_3^\times)^3:\ a^2+b^2+c^2=3abc\}
\]
of $3$-adic unit points of the Markoff surface, on which
$\GL_2(\bZ)\cong\operatorname{Out}(F_2)$, the extended mapping class group of
the torus, acts by the Vieta involutions and the coordinate permutations
(the \emph{Nielsen moves}, defined in \S\ref{sec:fixed}). The
label $m(v)$ of a primitive vector $v$ is the value at the base point
$o=(1,1,1)$ of a trace polynomial $Q_v$ with integer coefficients, and the action
satisfies $Q_v(P\ast\gamma)=Q_{\gamma v}(P)$ for $\gamma\in\SL_2(\bZ)$.

For $h$ in the finite-index subgroup $H_G=\SL_2(\bZ)\cap G^{-1}\SL_2(\bZ)G$,
both $h$ and $GhG^{-1}$ are integral, and for $v,Gv\in\bZ^2_\prim$ the
equality $m(hv)=m(Ghv)$ is the vanishing of the single polynomial
\[
 F(P,P')=Q_v(P)-Q_{Gv}(P')\qquad\text{at the point}\qquad
 (o\ast h,\,o\ast GhG^{-1})\in\cX^2 .
\]
The set of such points, as $h$ ranges over a coset of the finite-index
subgroup $J$ of $H_G$ that acts trivially on $\cX^2$ modulo $9$
(\S\ref{sec:proof-fixed}), has a compact closure $Y\subset\cX^2$. It
carries the $J$-invariant probability measure $\mu_Y$ that is the limit of
the uniform measures on the reductions of $Y$ modulo $3^n$, whose elements
we call \emph{states}.

The key point is a zero-one law: $\mu_Y(F=0)$ is either $0$ or $1$
(Lemma~\ref{lem:zeroone}). It rests on $p$-adic analytic interpolation in
the sense of Poonen~\cite{Poonen}. Since $J$ acts trivially on $\cX^2$
modulo $9$, for each $g\in J$ the iterates $g^n$ extend to a
$\bZ_3$-action $t\mapsto g^t$ given by a single restricted power series in
$t$, that is, one with coefficients in $\bZ_3$ tending to $0$
(\S\ref{sec:3adic} and Lemma~\ref{lem:interpolation}). By Strassmann's theorem, along each
orbit of this action $F$ either vanishes identically or has finitely many
zeros, and the ergodicity of $\mu_Y$ turns this into the dichotomy.

The alternative $\mu_Y(F=0)=1$ means $N(Gv')=N(v')$ for all
$v'$ in the corresponding orbit of $v$, whose directions are dense, so $G$
would be a linear isometry of the norm $N$. A rigidity lemma
(Lemma~\ref{lem:rigidity}), based on the explicit size of the corners of
$\ball$, shows that the only rational isometries of $N$ are the twelve
elements of $\cK$. Hence $\mu_Y(F=0)=0$.

Finally, to pass from measure zero on $Y$ to the count of lattice points
of norm at most $L$, we use the asymptotic count, due to Burrin, Nevo,
R\"uhr and Weiss~\cite{BNRW}, of the points of an orbit $Uv$ of a
finite-index subgroup $U\le\SL_2(\bZ)$ in the dilates $L\ball$. Its leading
coefficient, which we obtain from their argument
(Theorem~\ref{thm:cuspcount}), is proportional to the \emph{cusp width}
$[\Stab_{\SL_2(\bZ)}(v):\Stab_U(v)]$ divided by the index $[\SL_2(\bZ):U]$.

The $J$-orbit of $v$ decomposes into sub-orbits indexed by the cycles of
the parabolic stabilizer of $v$ on the finite set of states of $Y$ modulo
$3^n$, and the leading coefficient of a sub-orbit is proportional to the
length of its cycle. The equalities occur only in
the sub-orbits whose cycles consist of states with $F\equiv0\pmod{3^n}$,
and summing over these cycles gives the proportion
$\mu_Y(F\equiv0\bmod3^n)$, which tends to zero.
The count is applied to conjugates of the stabilizers of states modulo
$3^n$, which need not be congruence subgroups, so it is needed for
arbitrary subgroups of finite index.

\subsubsection*{Stage 3: summation over the graphs}
Proposition~\ref{prop:fixed} has no uniformity in $G$, whereas Stage 1
produces up to $(\log L)^{O(1)}$ graphs. Section~\ref{sec:sum} resolves
this by sorting the graphs into dyadic bands $2^j<I(G)\le2^{j+1}$. For a
large integer $j_0$, we apply Proposition~\ref{prop:fixed} to the finitely
many graphs with $I(G)\le2^{j_0}$.

For band $j$ we run the geometric argument of Stage 1 again, with the fan
of level $j^3$ in place of the level $\asymp\log L$, and we excise at once
the sectors containing the contact points of all integral forms of size
$2^{O(j)}$; the deleted angular widths have sum $O(1/j_0)$ over
$j\ge j_0$. In each pair of sectors of a fan of level $\asymp j^3$ finer than the
excised sectors, the collision pairs lying on one graph of band $j$ form a \emph{band piece}, which is
\emph{large} if it has at least $L^2/2^{20j}$ elements. At most one graph
of band $j$ has a large band piece in a given sector pair
(Lemma~\ref{lem:onegraph}), because two distinct rational graphs of
bounded complexity cannot both be exponentially close to the hyperplane
$\ell=0$.

There are $O(j^{12})$ sector pairs, so the large band pieces of band $j$
contribute $O(L^2j^{12}2^{-j})$ by Lemma~\ref{lem:indices}, while the
$O(2^{9j}j^{12})$ possible small band pieces contribute $O(L^2j^{12}2^{-11j})$.
The total contribution of band $j$ is therefore summable over $j$. Letting
$L\to\infty$, then $j_0\to\infty$, then $A_0\to\infty$ proves
Theorem~\ref{thm:main}.

\subsection{Acknowledgements and statement on AI use}
This project was primarily completed using ChatGPT Astra via Codex, and Claude Fable 5.1, using skills developed by the author and Taylor Dupuy. The author initiated the project and gave the model some of his ideas for approaching the problem, but the argument as it appears here is largely due to Astra.

\subsection{Organization and conventions}
Section~\ref{sec:dictionary} sets up the modular torus, the stable norm and
the dictionary between Markoff triples and lattice points, and fixes the
Farey terminology. Section~\ref{sec:geometry} proves the geometric
estimates on $\partial\ball$. Section~\ref{sec:fixed} carries out Stage 2
(Proposition~\ref{prop:fixed}); it uses only \S\ref{sec:dictionary}
and~\ref{sec:geometry}. Section~\ref{sec:graphs} carries out Stage 1 and
\S\ref{sec:sum} Stage 3, ending with the proof of
Theorem~\ref{thm:main}. Section~\ref{sec:remarks} discusses quantitative
refinements, the role of the prime $3$, and the relation to strong
approximation.

The letters $c,C,\kappa$ denote positive constants that depend only on the
stable norm $N$ (hence are absolute); their values may change from line to
line, and $C$ is large while $c,\kappa$ are small. Constants depending on
further parameters carry those parameters as subscripts, as in $C_{A_0}$
or $o_G(L^2)$. We write $f\ll g$ or $f=O(g)$ for $|f|\le Cg$, and
$f\asymp g$ for $f\ll g\ll f$. The Euclidean norm on $\bR^2$ and $\bR^4$ is
$|\cdot|$, and $|\alpha|$ is the dual Euclidean norm of a linear form. A
vector of $\bZ^2$ is \emph{primitive} if it is nonzero and its coordinates
are coprime; $\bZ^2_\prim$ is the set of primitive vectors. The \emph{height} of $v=(p,q)\in\bZ^2$ is
$\hgt(v)=\max(|p|,|q|)$. A \emph{direction} is a point of the projective
line $\bR\mathbb P^1$, that is, a line through the origin of $\bR^2$; a
\emph{ray} is a half-line from the origin. We write $\Gamma=\SL_2(\bZ)$
and $T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$.

\section{The modular torus, the stable norm, and Markoff triples}
\label{sec:dictionary}

\subsection{The modular torus}
Let $F_2=\langle x,y\rangle$ be the free group on two generators and let
$\rho:F_2\to\SL_2(\bZ)$ be the representation defined by
\[
 A:=\rho(x)=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 B:=\rho(y)=\begin{pmatrix}2&-1\\-1&1\end{pmatrix}.
\]
Then $\tr A=\tr B=\tr AB=3$ and $[A,B]=ABA^{-1}B^{-1}=-T^6$. Let $T'$ be the
transpose of $T$. Then $A=TT'$, $B=T^{-1}T'^{-1}$, $TAT^{-1}=AB$ and
$TBT^{-1}=A^{-1}$. Since $\PSL_2(\bZ)$ is generated by the images of $T$ and $T'$, and
$T'=T^{-1}A$, it is generated by the images of $T$, $A$ and $B$. As the
subgroup generated by $A$ and $B$ is normalized by $T$, its image
$\Gamma'$ in $\PSL_2(\bZ)$ is therefore normal.

The group $\Gamma'$ contains the commutator subgroup of $\PSL_2(\bZ)$,
because $\PSL_2(\bZ)/\Gamma'$ is generated by the image of $T$ and hence is
cyclic. It is contained in the commutator subgroup, because $A$ and $B$ map
to the identity in the abelianization $\bZ/6$ of $\PSL_2(\bZ)$: $T'$ is
conjugate to $T^{-1}$ in $\PSL_2(\bZ)$, so the images of $T$ and $T'$ in
$\bZ/6$ are inverse to each other, and $A=TT'$, $B=T^{-1}T'^{-1}$.

Thus $\Gamma'$ is the commutator subgroup of $\PSL_2(\bZ)$, of index six. It is
a free group of rank two, torsion free, with one cusp, and the quotient
$\mathbb T=\bH/\Gamma'$ is a complete hyperbolic once-punctured torus, the
\emph{modular torus}. The representation $\rho$ identifies $F_2$ with
$\pi_1(\mathbb T)$ and induces the isomorphism
$H_1(\mathbb T,\bZ)=F_2^{\mathrm{ab}}\cong\bZ^2$ sending $x,y$ to the standard
basis vectors $e_1,e_2$.

An element of $F_2$ is \emph{primitive} if it belongs to some free basis of
$F_2$; its class in $H_1(\mathbb T,\bZ)=\bZ^2$ is then a primitive
vector. We use the following classical facts from McShane and
Rivin~\cite{MR}.

\begin{enumerate}
\item[(F1)] (\cite{MR}*{Fact 2.2}) The map sending a primitive element to its homology class
induces a bijection between the set of conjugacy classes of primitive
elements of $F_2$, modulo inversion, and the set $\bZ^2_\prim/\{\pm1\}$ of
primitive vectors modulo sign. For a primitive vector $v$ we write $w_v$
for a primitive element of $F_2$ in the corresponding class; it is
well defined up to conjugacy and inversion.
\item[(F2)] (\cite{MR}*{Facts 2.2, 2.3 and Lemmas 2.4, 2.5}) The conjugacy classes of primitive elements, modulo
inversion, correspond bijectively to the free homotopy classes of
essential, non-peripheral, unoriented simple closed curves on $\mathbb T$,
and each such class contains a unique closed geodesic. The geodesic in
the class of $w_v$ has length
$N(v):=2\arcosh\bigl(|\tr\rho(w_v)|/2\bigr)$.
\item[(F3)] (\cite{MR}*{\S5}) The function $v\mapsto N(v)$ on
$\bZ^2_\prim$ extends uniquely to a norm $N$ on $\bR^2$, by homogeneity on
rational vectors and continuity. For independent integral vectors $h,g$
one has the strict inequality $N(h+g)<N(h)+N(g)$ \cite{MR}*{(5.2)}.
\end{enumerate}

Following \cite{DLN}, we call $N$ the \emph{stable norm} of the modular
torus, and $\ball=\{x\in\bR^2:N(x)\le1\}$ its unit ball. The strict inequality in (F3) implies that $\ball$ is
\emph{strictly convex}, that is, its boundary $\partial\ball$ contains no
line segment: a segment in $\partial\ball$ would span a two-dimensional
cone on which $N$ is linear, and this cone contains two independent
integral vectors $h,g$, for which then $N(h+g)=N(h)+N(g)$. Since $N$ is a
norm, there are constants with $c|x|\le N(x)\le C|x|$.

Two primitive vectors $u,v$ with $\det(u,v)=\pm1$ are called \emph{Farey
neighbours}. If $u,v$ are Farey neighbours, then $w_u,w_v$ can be chosen
to form a free basis of $F_2$ \cite{MR}*{Theorem 2.6}; then $w_uw_v$ is a
primitive element with homology class $u+v$, and by (F1) we may take
$w_{u+v}=w_uw_v$. For the holonomy matrices $U=\rho(w_u)$,
$V=\rho(w_v)$ the trace identity $\tr(UV)+\tr(U^{-1}V)=\tr U\tr V$ and the
Fricke identity
\begin{equation}\label{eq:fricke}
 (\tr U)^2+(\tr V)^2+(\tr UV)^2=\tr U\,\tr V\,\tr UV+\tr[U,V]+2
\end{equation}
hold. Since $[U,V]$ is conjugate to $[A,B]^{\pm1}=-T^{\pm6}$ (by Nielsen's
theorem~\cite{MKS}, the commutator of a free basis of $F_2$ is conjugate to
$[x,y]$ or its inverse), $\tr[U,V]=-2$.

\subsection{Labels}
For a primitive vector $v$ define its \emph{label}
\[
 m(v):=\tfrac13\,\tr\rho(w_v)\in\tfrac13\bZ .
\]
We shall see in Lemma~\ref{lem:dictionary} that $m(v)$ is a positive
integer, in fact a Markoff number, so that the length formula
\eqref{eq:length} is a restatement of (F2).

For Farey neighbours $u,v$, applying the trace identity
to $U,V$ gives
\begin{equation}\label{eq:fareytrace}
 m(u+v)+m(u-v)=3\,m(u)\,m(v),
\end{equation}
and \eqref{eq:fricke} with $\tr[U,V]=-2$ gives the \emph{Markoff relation}
\begin{equation}\label{eq:fricke-labels}
 m(u)^2+m(v)^2+m(u+v)^2=3\,m(u)\,m(v)\,m(u+v).
\end{equation}

Let
\[
 r=\begin{pmatrix}0&1\\-1&1\end{pmatrix},\qquad
 s=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\qquad
 \cK=\langle r,s\rangle\subset\GL_2(\bZ),
\]
and let $\sect$ be the closed sector
\[
 \sect=\{(p,q)\in\bR^2:\ 0\le2p\le q\},
\]
consisting of the origin and the vectors of slope $p/q\in[0,1/2]$ in the
upper half-plane. By Lemma~\ref{lem:dictionary} below, $\cK$ preserves
labels and the norm $N$, and every $\cK$-orbit of primitive vectors meets
$\sect$ in exactly one vector. A \emph{sorted} Markoff triple is a Markoff triple $(a,b,c)$ with
$a\le b\le c$.

\subsection{Farey neighbours, the Farey tree, and Farey fans}\label{sec:farey}
We collect the elementary facts about Farey neighbours that are used
throughout; all of them are classical \cite{HardyWright}*{Chapter III}.
Recall that primitive vectors $u,v$ are Farey neighbours if
$\det(u,v)=\pm1$; then $u+v$ is primitive, and it is a Farey neighbour of
both $u$ and $v$. We call $u+v$ the \emph{mediant} of $u$ and $v$.

\emph{The Farey tree of the sector.} The boundary vectors $e_2=(0,1)$ and
$f:=(1,2)$ of $\sect$ are Farey neighbours. Starting from the pair $(e_2,f)$
and repeatedly inserting mediants produces a binary tree of primitive vectors of $\sect$: the root is
$e_2+f=(1,3)$, and a node $v$, obtained as the mediant of two Farey neighbours
$u$ and $u'$ (its \emph{Farey parents}, with $u$ of smaller slope than $u'$),
has the two children $u+v$ (with parents $u,v$) and $v+u'$ (with parents
$v,u'$).

Every primitive vector $v$ of $\sect$ with $v\ne e_2,f$ occurs exactly
once in this tree. Indeed $v=(p,q)$ with $0<2p<q$ can be written
$v=\alpha e_2+\beta f$ with $\alpha=q-2p>0$ and $\beta=p>0$ coprime, and the
subtractive Euclidean algorithm applied to $(\alpha,\beta)$ traces the unique
path from the root to $v$.

Moreover, if $v$ is not the root, then one of its
parents is the mediant of the other parent and of a third vector $u''$, and
then $u-u'=\pm u''$; $u''$ is an earlier node of the tree or one of $e_2,f$.
For the root, $u-u'=e_2-f=-(1,1)$.

\emph{Farey fans.} For an integer $H\ge1$, the \emph{Farey fan of level
$H$} is the finite set $\mathcal F_H$ of rays $\bR_{>0}v$ through the
primitive vectors $v$ with $\hgt(v)\le H$. The connected components of
$\bR^2\setminus\bigl(\{0\}\cup\bigcup\mathcal F_H\bigr)$ are open convex
cones, which we call the
\emph{Farey sectors of level $H$}. The two primitive vectors $u,v$ of height
at most $H$ spanning the boundary rays of a sector are Farey neighbours,
and their mediant has height $>H$ (otherwise its ray would lie inside the
sector).

In the octant $0\le p\le q$ the rays of $\mathcal F_H$ are the
rays of slope $p/q$ with $p/q$ in the Farey sequence of order $H$, and a
sector of level $H$ with boundary slopes $a/b<c/d$ ($bc-ad=1$, $b,d\le H$,
$b+d>H$) has slope width $1/(bd)$. The other octants are obtained by the
symmetries $(p,q)\mapsto(\pm p,\pm q),(q,p)$.

The number of sectors of
level $H$ is $\asymp H^2$, since the number of primitive vectors of height
at most $H$ is $\asymp H^2$. The fan $\mathcal F_1$ consists of the eight
rays through $\pm e_1,\pm e_2,\pm(e_1+e_2),\pm(e_1-e_2)$, the primitive
vectors of height one; the first six of these vectors have label $1$ and
the last two have label $2$. The fans are nested: $\mathcal F_H\subset\mathcal F_{H'}$ for
$H\le H'$, so every sector of level $H'$ is contained in a sector of level
$H$.

\subsection{The dictionary}
\begin{lemma}\label{lem:dictionary}
The following statements hold.
\begin{enumerate}
\item The group $\cK$ is dihedral of order twelve, and every $k\in\cK$
preserves the label and the norm: $m(kv)=m(v)$ for $v\in\bZ^2_\prim$ and
$N(kx)=N(x)$ for $x\in\bR^2$.
\item Every $\cK$-orbit in $\bZ^2_\prim$ meets $\sect$ in exactly one point.
\item The map sending $(0,1)$ to $(1,1,1)$, $(1,2)$ to $(1,1,2)$, and
every other primitive vector $v\in\sect$ to the sorted triple formed by
the labels of $v$ and of its two Farey parents, is a bijection from
$\bZ^2_\prim\cap\sect$ onto the set of sorted Markoff triples. Under this
bijection the largest coordinate of the triple is $m(v)$.
In particular $m(v)$ is a positive integer for every primitive $v$, and
the length formula \eqref{eq:length} holds.
\item As $L\to\infty$,
\begin{equation}\label{eq:Tlength}
 \#\{v\in\bZ^2_\prim\cap\sect:\ N(v)\le L\}\sim c_N L^2
\end{equation}
for a constant $c_N>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) One checks $r^3=-I$, $s^2=I$ and $srs=r^{-1}$, so $\cK$ is dihedral of
order twelve. The substitutions $(x,y)\mapsto(y^{-1},xy)$ and
$(x,y)\mapsto(x^{-1},xy)$ define automorphisms $\phi_1,\phi_2$ of $F_2$, and
$\rho\circ\phi_i$ has the same traces $(3,3,3)$ as $\rho$ on $x,y,xy$.

The representation $\rho$ is irreducible ($A$ and $B$ have no common
eigenvector), and an irreducible representation of $F_2$ in $\SL_2$ is
determined up to conjugacy by the traces of $x,y,xy$ (the classical
theorem of Fricke and Vogt; see \cite{Goldman}*{Theorem A}).

Hence $\rho\circ\phi_i$ is conjugate to $\rho$, and
$\tr\rho(\phi_i(w))=\tr\rho(w)$ for every $w\in F_2$. The automorphism
$\phi_i$ sends $w_v$ to a primitive element with homology class
$k_iv$, where $k_1=r$ and $k_2=s$ are the matrices induced on
$H_1=\bZ^2$ ($\phi_1$ induces $e_1\mapsto-e_2$, $e_2\mapsto e_1+e_2$, and
$\phi_2$ induces $e_1\mapsto-e_1$, $e_2\mapsto e_1+e_2$). Therefore $m(rv)=m(v)$
and $m(sv)=m(v)$ for all primitive $v$, hence $m(kv)=m(v)$ for $k\in\cK$,
and $N(kv)=N(v)$; by homogeneity and continuity $N\circ k=N$ on $\bR^2$.

(b) The element $-I=r^3$ lies in $\cK$, and $\cK/\{\pm I\}$ acts on slopes
by the two maps $\sigma\mapsto1/(1-\sigma)$ (induced by $r$) and
$\sigma\mapsto1-\sigma$ (induced by $s$). The six images of the interval
$[0,1/2]$ under this group of order six are the intervals
\[
 [0,\tfrac12],\ [\tfrac12,1],\ [1,2],\ [2,\infty],\ [\infty,-1],\ [-1,0]
\]
of $\bR\mathbb P^1$, which cover $\bR\mathbb P^1$ and have disjoint interiors.
The endpoints form the two orbits $\{0,1,\infty\}$ and $\{1/2,2,-1\}$, each
of which meets $[0,1/2]$ once. Hence every direction has exactly one
$\cK$-image of slope in $[0,1/2]$, and of the two primitive vectors on that
direction exactly one has $q>0$, since the slope is finite.

(c) We show that the map of (c) sends the Farey tree of $\sect$ to the tree
of sorted Markoff triples, root to root and children to children; such a
map of rooted binary trees is a bijection.

Let $v\in\sect$ be primitive, $v\ne e_2,f$, with Farey parents $u,u'$.
We claim: $m(u),m(u'),m(v)$ are positive integers, the sorted triple formed
by them is a Markoff triple with largest coordinate $m(v)$, and the triples
of the two children of $v$ are the two children of this triple.
By \eqref{eq:fareytrace} applied to the Farey neighbours $u,u'$ and the
relation $u-u'=\pm u''$ of \S\ref{sec:farey},
\[
 m(v)=3\,m(u)\,m(u')-m(u'')
\]
with $u''$ an earlier node or one of $e_2,f,(1,1)$; here $m(e_2)=\tr B/3=1$,
$m(f)=\tr(AB^2)/3=2$ ($AB^2$ is the holonomy of $f=e_1+2e_2$) and
$m(1,1)=\tr AB/3=1$. For the root $v=(1,3)$ this gives $m(v)=6-1=5$, and
$(1,2,5)$ is a Markoff triple with the two children $(1,5,13)$ and
$(2,5,29)$ attached to $(1,4)=e_2+v$ and $(2,5)=v+f$.

For a general node, induction along the tree together with the Markoff
relation \eqref{eq:fricke-labels} shows that $(m(u),m(u'),m(v))$ is a Markoff
triple. The child $u+v$, with parents $u,v$, has label $3m(u)m(v)-m(u')$,
and the child $v+u'$, with parents $v,u'$, has label $3m(v)m(u')-m(u)$. If
$(a,b,c)$ is the sorted triple formed by $m(u),m(u'),m(v)$, the triples of
the two children of $v$ are the two children $(a,c,3ac-b)$ and $(b,c,3bc-a)$ of $(a,b,c)$, and
$3ac-b\ge3c-b\ge2c>c$ shows that the new label is the largest coordinate.

On the other side, the sorted Markoff triples form a tree under the Vieta
involutions.
If $(a,b,c)$ is a sorted Markoff triple, then $c'=3ab-c=(a^2+b^2)/c$ is a
positive integer. If $(a,b)\ne(1,1)$, then the quadratic
$z^2-3abz+a^2+b^2$, whose roots are $c$ and $c'$, takes at $z=b$ the value
\[
 a^2-(3a-2)b^2<0,
\]
so $0<c'<b<c$. Hence the sorted rearrangement of $(c',a,b)$ is a sorted Markoff
triple with maximum $b<c$, the \emph{parent} of $(a,b,c)$, and $(a,b,c)$ is
one of the two children of its parent.

If $a=b$, the
equation forces $a=b=1$ and $c\in\{1,2\}$; if $b=c$ it forces
$a=b=c=1$. Hence every sorted triple other than $(1,1,1)$ and $(1,1,2)$
has $a<b<c$, two distinct sorted children and a unique parent. Descending
along parents leads to $(1,2,5)$, so the sorted triples other than
$(1,1,1)$ and $(1,1,2)$ form a binary tree rooted at $(1,2,5)$ in which
each triple occurs exactly once.

The map sending $v$ to the sorted triple formed by $m(u),m(u'),m(v)$ is a
map of rooted binary trees that respects the children, so it is a bijection.
Together with $e_2\mapsto(1,1,1)$ and $f\mapsto(1,1,2)$ this proves (c).
In particular every label is a positive integer, and the formula for
$N(v)$ in (F2) becomes the length formula \eqref{eq:length}.

(d) The region $\sect\cap L\ball$ is convex with perimeter $O(L)$, so the
number of lattice points in it is $\area(\sect\cap\ball)L^2+O(L)$. M\"obius
inversion over the common divisor of the coordinates gives
$\#(\bZ^2_\prim\cap\sect\cap L\ball)=\area(\sect\cap\ball)L^2/\zeta(2)+O(L\log L)$,
which is \eqref{eq:Tlength} with $c_N=\area(\ball)/(12\zeta(2))$; here we
used that $\ball$ is $\cK$-invariant by (a) and that the twelve images of
$\sect$ under $\cK$ tile the plane by (b).
\end{proof}

\begin{remark}
Lemma~\ref{lem:dictionary} identifies $T(X)$ with the number of primitive
vectors of $\sect$ with $N\le L$, and $D(X)$ with the number of
distinct values of $N$ on them, where $L=2\arcosh(3X/2)$; this is the form
in which Theorem~\ref{thm:main} is proved in \S\ref{sec:proof-main}.
\end{remark}

\section{The boundary of the McShane--Rivin unit ball along Farey sectors}
\label{sec:geometry}

\subsection{Supporting functionals and corners}\label{sec:supports}
A \emph{supporting functional} of $N$ at a nonzero vector $x$ is a linear
form $\alpha$ on $\bR^2$ with
\[
 \alpha\le N\quad\text{on }\bR^2\qquad\text{and}\qquad\alpha(x)=N(x).
\]
Geometrically, $\{\alpha=N(x)\}$ is a supporting line of the convex body
$N(x)\ball$ at the boundary point $x$.

The set
\[
 \partial N(x):=\{\alpha\in(\bR^2)^*:\ \alpha\le N,\ \alpha(x)=N(x)\}
\]
of supporting functionals at $x$ (the subdifferential of $N$ at $x$) is a
nonempty compact convex set that depends only on the ray through $x$; it
consists of a single functional exactly when $\partial\ball$ is
differentiable at $x/N(x)$.

We call $\alpha/|\alpha|\in S^1$ the
\emph{normal direction} of a supporting functional $\alpha$ at $x$; it is an outward unit normal of
$\partial\ball$ at $x/N(x)$. For two linear forms or vectors we write
$\angle(\alpha,\beta)\in[0,\pi]$ for the angle between them, and for a set
$\{\beta,-\beta\}$ we write $\angle(\alpha,\{\beta,-\beta\})=\min(\angle(\alpha,\beta),\angle(\alpha,-\beta))$,
the angle between the lines they span.

Since $c|y|\le N(y)\le C|y|$,
every supporting functional satisfies $c\le|\alpha|\le C$. A supporting
functional is determined by its normal direction $n=\alpha/|\alpha|$, as
$\alpha=n/\max_\ball n$, and the support function $n\mapsto\max_\ball n$ of
$\ball$ is positive and Lipschitz on the unit circle; hence
$|\alpha-\alpha'|\le C\,|\alpha/|\alpha|-\alpha'/|\alpha'||$ for
supporting functionals $\alpha,\alpha'$.

Strict convexity of $\ball$ has the following consequence, used
repeatedly. For every nonzero linear form $\beta$ there is a unique point
$x_\beta\in\partial\ball$ with $\beta(x_\beta)=\max_\ball\beta$; we call
$x_\beta$ the \emph{contact point} of $\beta$. Equivalently, $\beta$ is a
positive multiple of a supporting functional at $x_\beta$ and at no other
boundary point.

As $x$ runs once around $\partial\ball$ in the positive
sense, the normal directions of the supporting functionals at $x$ run once
around $S^1$ in the positive sense, monotonically; the normal directions at
a fixed boundary point $x$ form a closed arc of $S^1$, which is a single
point unless $\partial\ball$ has a corner at $x$.

The one-sided directional derivative of the convex function $N$ at $x$
in the direction $h$ is
\[
 D_hN(x)=\lim_{t\downarrow0}\frac{N(x+th)-N(x)}{t}=\max_{\alpha\in\partial N(x)}\alpha(h).
\]
The \emph{corner jump}
\[
 J_N(x;h):=D_hN(x)+D_{-h}N(x)\ \ge0
\]
measures the opening of the corner of the graph of $N$ at $x$ in the
direction $h$; it vanishes for all $h$ if and only if $N$ is differentiable
at $x$. If $\partial N(x)$ is a segment with endpoints $\alpha^+,\alpha^-$, the
\emph{extreme supporting functionals} at $x$, then
$J_N(x;h)=|(\alpha^+-\alpha^-)(h)|$ for every $h$.

\subsection{The corner formula and the exponential estimate}
The next proposition contains the geometric input of the paper. Its first
part says that $\partial\ball$ has a corner at every rational direction
and computes its size; its second part says that between two consecutive
rays of the fan of level $H$ the boundary is flat to within $e^{-\kappa H}$.

\begin{proposition}\label{prop:turn}
There are constants $c,C,\kappa>0$ with the following properties.
\begin{enumerate}
\item (Corner formula.) For every primitive $u$ and every $h\in\bR^2$,
\begin{equation}\label{eq:corner}
 J_N(u;h)=4\,|\det(u,h)|\,\log\coth\bigl(N(u)/2\bigr).
\end{equation}
In particular $N$ is not differentiable at any rational direction, and
the two extreme supporting functionals $\alpha^\pm$ at $u$ satisfy
$|\det(\alpha^+,\alpha^-)|=4N(u)\log\coth(N(u)/2)$. If $\hgt(u)\le H$,
then the normal directions of $\alpha^+$ and $\alpha^-$ differ by an
angle of at least $ce^{-CH}$.
\item (Flatness of sectors.) Let $\Sigma$ be a Farey sector of level
$H\ge1$ with boundary vectors $u,v$. Let $\alpha$ be the supporting
functional at $u$ with $\alpha(v)=D_vN(u)$, and $\beta$ the supporting
functional at $v$ with $\beta(u)=D_uN(v)$; by (a) each is unique. We call
$\alpha$ and $\beta$ the \emph{inward} supporting functionals at $u$ and
$v$ (they are the extreme supporting functionals whose normal directions
are closest to the normal directions at points of $\Sigma$). Then
\[
 |\alpha-\beta|\le Ce^{-\kappa H},
\]
and every supporting functional at every point of $\Sigma$ lies within
$Ce^{-\kappa H}$ of $\alpha$ (and of $\beta$).
\item (Total turning.) The sum, over all Farey sectors $\Sigma$ of level
$H$, of the angular width of the arc of normal directions of supporting
functionals at points of $\Sigma$ is at most $Ce^{-\kappa H}$.
\end{enumerate}
\end{proposition}

We first fix notation for the holonomy of a pair of Farey neighbours. Let $u,v$ be Farey neighbours with
$\det(u,v)=1$, and let $U=\rho(w_u)$, $V=\rho(w_v)$ be holonomy matrices of
a free basis $(w_u,w_v)$ lifting $(u,v)$. Their traces
\[
 x:=\tr U=3m(u),\qquad y:=\tr V=3m(v),\qquad z:=\tr UV=3m(u+v)
\]
are positive by Lemma~\ref{lem:dictionary}. Put $\lambda=e^{N(u)/2}$ and $\mu=e^{N(v)/2}$, so that
$x=\lambda+\lambda^{-1}$ and $y=\mu+\mu^{-1}$, and conjugate the pair $(U,V)$ by an element of $\SL_2(\bR)$ so that
$U=\operatorname{diag}(\lambda,\lambda^{-1})$ and
$V=\left(\begin{smallmatrix}a&b_1\\b_2&d\end{smallmatrix}\right)$ with $ad-b_1b_2=1$.

Since $\tr[U,V]=-2$, and $\tr[U,V]=2ad-b_1b_2(\lambda^2+\lambda^{-2})$ by
direct computation, we get $b_1b_2(\lambda-\lambda^{-1})^2=4$, hence
\begin{equation}\label{eq:bc-ad}
 b_1b_2=\frac4{(\lambda-\lambda^{-1})^2},\qquad
 ad=1+b_1b_2=\coth^2\bigl(N(u)/2\bigr).
\end{equation}

As $a+d=y>0$ and $ad>0$, both $a$ and $d$ are positive. The words
$w_u^nw_v$ and $w_u^nw_v^{-1}$ are primitive with homology classes
$nu+v$ and $nu-v$, and
\begin{equation}\label{eq:fan-trace}
 \tr(U^nV)=\lambda^na+\lambda^{-n}d,\qquad
 \tr(U^nV^{-1})=\lambda^nd+\lambda^{-n}a .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:turn}]
\emph{The corner formula.} Let $u$ be primitive and choose $v$ with
$\det(u,v)=1$, with the notation above. Since $N$ is convex and
homogeneous, the one-sided derivative in the direction $v$ is a limit
along the primitive vectors $nu+v$:
\[
 D_vN(u)=\lim_{n\to\infty}\bigl(N(nu+v)-nN(u)\bigr),
\]
because $N(nu+v)-nN(u)=n\bigl(N(u+v/n)-N(u)\bigr)$.

By \eqref{eq:fan-trace} and $N=2\arcosh(\tr/2)=2\log\tr+o(1)$,
\[
 N(nu+v)=2\log(\lambda^na+\lambda^{-n}d)+o(1)=nN(u)+2\log a+o(1),
\]
so $D_vN(u)=2\log a$, and likewise $D_{-v}N(u)=2\log d$. Hence, by
\eqref{eq:bc-ad},
\[
 J_N(u;v)=2\log(ad)=4\log\coth\bigl(N(u)/2\bigr).
\]

For general $h$, write $h=\det(u,h)\,v+tu$; adding a multiple of $u$ does not change
$J_N(u;\cdot)$, since $\alpha(u)=N(u)$ for all $\alpha\in\partial N(u)$, and
$J_N(u;sh)=|s|J_N(u;h)$. This proves \eqref{eq:corner}.

Since $J_N(u;v)>0$, $N$ is not differentiable at $u$, so $\partial N(u)$ is a
nondegenerate segment with endpoints $\alpha^\pm$, and
$(\alpha^+-\alpha^-)(u)=0$, $|(\alpha^+-\alpha^-)(v)|=J_N(u;v)$ give
$\alpha^+-\alpha^-=\pm J_N(u;v)\det(u,\cdot)$. Identifying linear forms
with vectors, we get $\det(\alpha^+,\alpha^-)=\det(\alpha^+,\alpha^--\alpha^+)
=\mp J_N(u;v)\,\alpha^+(u)$, whose absolute value is
$4N(u)\log\coth(N(u)/2)$. As $c\le|\alpha^\pm|\le C$, the angle $\theta$
between $\alpha^+$ and $\alpha^-$ satisfies
\[
 \sin\theta\ \ge\ cN(u)\log\coth(N(u)/2)\ \ge\ cN(u)e^{-N(u)},
\]
using $\log\coth(t/2)\ge2e^{-t}$. If $\hgt(u)\le H$ then
$N(u)\le C|u|\le CH$, and $N(u)\ge2\arcosh(3/2)>1$, so $\theta\ge ce^{-CH}$.

\emph{The larger root.} Let $\Sigma$ be a Farey sector of level $H\ge1$
with boundary vectors $u,v$, $\det(u,v)=1$. We claim that
\begin{equation}\label{eq:larger-root}
 m(u-v)\le\max\bigl(m(u),m(v)\bigr),\qquad\text{hence}\qquad
 m(u+v)\ge2\max\bigl(m(u),m(v)\bigr)>m(u-v).
\end{equation}
The numbers $3m(u+v)$ and $3m(u-v)$ are the two roots of
$Z^2-xyZ+x^2+y^2=0$, since the triples $(m(u),m(v),m(u\pm v))$
satisfy the Markoff relation \eqref{eq:fricke-labels}, applied to $u,v$ and to
$u,-v$; so the claim says that $z=3m(u+v)$ is the
\emph{larger} root.

The second statement follows from the first by
\eqref{eq:fareytrace}, since
\[
 m(u+v)=3m(u)m(v)-m(u-v)\ge3\max\bigl(m(u),m(v)\bigr)-\max\bigl(m(u),m(v)\bigr).
\]

The first statement holds for the eight sectors of level $1$. Their
boundary vectors are consecutive among the eight primitive vectors of
height one, $\pm e_1,\pm(e_1+e_2),\pm e_2,\pm(e_1-e_2)$, so the difference
of the two boundary vectors of each sector is one of
$\pm e_1,\pm e_2$, of label $1$, while every label is at
least $1$.

If it holds for a sector with boundary $u,v$, it holds for the two sectors with
boundaries $u,u+v$ and $u+v,v$ obtained by inserting the mediant: for the
first, $m(u-(u+v))=m(v)\le\max(m(u),m(u+v))$ by the second statement for
$(u,v)$. Since every sector of level $H\ge1$ arises from a sector of level
$1$ by successive mediant insertions, the claim follows by induction.

(The restriction to sectors of fans of level
$H\ge1$ matters: $e_1$ and $e_2$ are Farey neighbours, but the ray through
$e_1+e_2$ separates them in every fan, and for this pair the mediant
$e_1+e_2$ carries the smaller root, since $m(e_1+e_2)=1<2=m(e_1-e_2)$.)

\emph{The expanding entry.} Keep $u,v,\Sigma$ as above and put
\[
 P:=(\lambda-\lambda^{-1})(\mu-\mu^{-1})=\sqrt{(x^2-4)(y^2-4)} .
\]
Since $x,y\ge3$ we have $\lambda,\mu\ge(3+\sqrt5)/2$ and $P\ge5$. The two
roots of $Z^2-xyZ+x^2+y^2$ are $(xy\pm\sqrt{x^2y^2-4x^2-4y^2})/2$, and
$x^2y^2-4x^2-4y^2=P^2-16$; by the larger root claim,
\[
 z=\frac{xy+\sqrt{P^2-16}}2 .
\]

Compare $z$ with $z_0:=\lambda\mu+(\lambda\mu)^{-1}=(xy+P)/2$. The
difference
\[
 \xi:=z_0-z=\frac{P-\sqrt{P^2-16}}2=\frac8{P+\sqrt{P^2-16}}
\]
satisfies $0<\xi\le\min(1,5/P)$ for $P\ge5$.

Solving $a+d=y$ and
$\lambda a+\lambda^{-1}d=z$ for the entry $a$ of $V$ gives
\[
 a=\frac{z-\lambda^{-1}y}{\lambda-\lambda^{-1}}
  =\mu-\frac\xi{\lambda-\lambda^{-1}}=\mu(1-\delta),\qquad
 \delta=\frac\xi{\mu(\lambda-\lambda^{-1})}\le\frac5{P\mu(\lambda-\lambda^{-1})}.
\]
A direct evaluation gives $0<\delta<1/5$, and
$\delta\le C\lambda^{-2}\mu^{-2}=Ce^{-N(u)-N(v)}$. Therefore
\begin{equation}\label{eq:expanding}
 |2\log a-N(v)|=2|\log(1-\delta)|\le Ce^{-N(u)-N(v)} .
\end{equation}

\emph{Flatness of the sector.} By (a), $\partial N(u)$ is a segment whose
endpoints take values at $v$ differing by $J_N(u;v)>0$; so $\alpha$ is the
endpoint at which the value at $v$ is larger, and
$\alpha(v)=D_vN(u)=2\log a$, $\alpha(u)=N(u)$. Interchanging the roles
of $u$ and $v$ (the computation of the expanding entry used only the
traces $x,y,z$ and the trace identities, which are symmetric in $u$ and
$v$) gives $\beta(v)=N(v)$ and $|\beta(u)-N(u)|\le Ce^{-N(u)-N(v)}$. Hence
\[
 |(\alpha-\beta)(u)|+|(\alpha-\beta)(v)|\le Ce^{-N(u)-N(v)} .
\]
The dual basis of $(u,v)$ consists of the forms $\det(\cdot,v)$ and
$\det(u,\cdot)$, of Euclidean norm $|v|,|u|\le\sqrt2H$, so
$|\alpha-\beta|\le CHe^{-N(u)-N(v)}$. Finally $N(u)+N(v)\ge N(u+v)\ge
c|u+v|\ge c\,\hgt(u+v)\ge cH$, because the mediant has height $>H$. Thus
$|\alpha-\beta|\le CHe^{-cH}\le Ce^{-\kappa H}$.

Let $\mathcal A_\Sigma\subset S^1$ be the set of normal directions of
supporting functionals at points of $\Sigma$, together with the normal
directions of $\alpha$ and $\beta$. Supporting functionals $\gamma_t$ at the
points $u+tv$ of $\Sigma$ converge to $\alpha$ as $t\downarrow0$. Since
$\gamma_t\le N$ and $\gamma_t(u+tv)=N(u+tv)$, every limit point of
$\gamma_t$ lies in $\partial N(u)$ and takes at $v$ a value at least
$\lim_{t\downarrow0}(N(u+tv)-N(u))/t=D_vN(u)$, so it is $\alpha$. Likewise,
supporting functionals at the points $v+tu$ converge to $\beta$. By the
monotonicity of normal directions, $\mathcal A_\Sigma$ is therefore the
closed arc from $\alpha/|\alpha|$ to $\beta/|\beta|$ traversed in the
positive sense.

The arc $\mathcal A_{-\Sigma}$ of the opposite sector is $-\mathcal A_\Sigma$, and
the two arcs have disjoint interiors. Two antipodal arcs with disjoint
interiors have length at most $\pi$. An arc of length at most $\pi$ whose
endpoints are at chord distance $\varepsilon$ has length at most
$\pi\varepsilon/2$, and here $\varepsilon\le2|\alpha-\beta|/|\alpha|\le Ce^{-\kappa H}$.

Hence every normal direction at a point of $\Sigma$ is within angle
$Ce^{-\kappa H}$ of that of $\alpha$, and by the Lipschitz dependence of a
supporting functional on its normal direction (\S\ref{sec:supports}) every
supporting functional at a point of $\Sigma$ is within $Ce^{-\kappa H}$ of
$\alpha$. This proves (b).

\emph{Total turning.} The fan of level $H$ has $O(H^2)$ sectors, so the
sum of the lengths of the arcs $\mathcal A_\Sigma$ is $O(H^2e^{-\kappa H})$,
which is $O(e^{-\kappa'H})$ for a smaller $\kappa'$. This proves (c).
\end{proof}

\begin{remark}\label{rem:corners}
Doan, Li and Nguyen~\cite{DLN}*{Proposition 4.1 and (9)} prove part (a),
by essentially the same computation, for every complete hyperbolic
once-punctured torus of finite area. Part (a) also follows from the work
of Gaster~\cite{Gaster}*{Propositions 1.8 and 2.2}, who computes the
one-sided derivatives of Fock's function at rational points from the
lengths of iterated Dehn twists. In the notation of the proof of (a), his
Proposition 2.2 gives $D_vN(u)$ and $D_{-v}N(u)$ in terms of $m(u)$, $m(v)$
and $m(u\mp v)$, and the Markoff relation \eqref{eq:fricke-labels} reduces
their sum to \eqref{eq:corner}. Hines~\cite{Hines}*{Theorem on p.~6}
computed these derivatives earlier, for the function $l/q$ with $l$ the
length, but his formulas lose a factor $2$ in an exponent: in the limit on
his p.~7 the exponent $2q$ becomes $q$. Corrected, the exponent $q$ of the
fractions in both formulas of his Theorem is $2q$, and his formula for the
jump of the derivative on p.~8 reads $\coth^{4q}(l/2)$ instead of
$\coth^{2q}(l/2)$, in agreement with \eqref{eq:corner}.
\end{remark}

\subsection{Contact points of integral forms, and the excision of sectors}
\label{sec:excision}
A linear form $\beta=(\beta_1,\beta_2)$ on $\bR^2$, $\beta(x)=\beta_1x_1+\beta_2x_2$,
is \emph{integral} if $\beta_1,\beta_2\in\bZ$, and its size is
$|\beta|=(\beta_1^2+\beta_2^2)^{1/2}$.

\begin{lemma}\label{lem:contacts}
The following statements hold.
\begin{enumerate}
\item For $M\ge1$, the contact points $x_\beta$ of the nonzero integral
forms $\beta$ with $|\beta|\le M$ lie on at most $C\log^2(2+M)$ rays.
\item Let $H\ge1$ and $k\ge1$ with $\sqrt k\le cH$ for a sufficiently small
constant $c$. The union of any $k$ Farey sectors of level $H$ has angular
width at most $C\sqrt k/H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\beta,\beta'$ be integral forms of size at most $M$ that are not
positive multiples of each other. The angle between them is at least
$M^{-2}$: it is $\pi$ if $\beta'$ is a negative multiple of $\beta$, and
otherwise $|\det(\beta,\beta')|\ge1$ gives
$\angle(\beta,\beta')\ge\sin\angle(\beta,\beta')\ge M^{-2}$. Choose $H_0=\lceil C\log(2+M)\rceil$ so large that the total
turning bound of Proposition~\ref{prop:turn}(c) at level $H_0$ is smaller
than $M^{-2}$. The normal directions at the points of one open sector of
level $H_0$ then form an arc of length $<M^{-2}$, so the integral forms of
size at most $M$ whose contact points lie in that sector are positive
multiples of one another, and therefore have one and the same contact
point. Hence the contact points lying in open sectors lie on at most
$O(H_0^2)$ rays, and the contact points lying on rays of the fan lie on at
most $O(H_0^2)$ rays, namely the rays of $\mathcal F_{H_0}$.

(b) By the symmetries of the fan it suffices to treat sectors in the
octant $0\le p\le q$, where a sector of level $H$ consists of the vectors
$(p,q)$ with $p/q$ strictly between consecutive terms $a/b<c/d$ of the
Farey sequence of order $H$;
here $bc-ad=1$, $b,d\le H$, $b+d>H$, and the sector has slope width
$1/(bd)$, which is comparable to its angular width. Fix an integer $n$
with $1\le n\le H/2$. A
sector having an endpoint of denominator $b\le n$ has its other
denominator $d>H-b\ge H/2$, hence slope width $O(1/(bH))$; since there are
at most $b$ fractions of denominator $b$ in $[0,1]$, each bounding two
sectors, the sectors with an endpoint of denominator at most $n$ have
total width $O(n/H)$. Every other sector has both denominators $>n$ and
their sum $>H$, so $bd\ge n(H-n)\ge nH/2$ and its width is $O(1/(nH))$.
Thus $k$ sectors have total width $O(n/H+k/(nH))$; taking $n\asymp\sqrt k$
gives the claim, the hypothesis on $k$ ensuring $n\le H/2$.
\end{proof}

\begin{definition}[Excision]\label{def:excision}
Let $M\ge1$ and let $H$ be an integer with $H\ge C_{\mathrm{exc}}\log(2+M)$,
where $C_{\mathrm{exc}}$ is a sufficiently large constant fixed once and
for all. The \emph{$(M,H)$-excision} removes from the plane:
\begin{itemize}
\item every ray of the fan $\mathcal F_H$;
\item every Farey sector of level $H$ whose closure contains the contact
point $x_\beta$ of an integral form $\beta$ with $0<|\beta|\le M$.
\end{itemize}
(When $x_\beta$ lies on a ray of $\mathcal F_H$, both sectors adjacent to
that ray are excised.)
The sectors removed are called \emph{excised}; the remaining sectors of
level $H$ are \emph{retained}. A vector is \emph{retained} if it lies in a
retained sector, and \emph{excised} otherwise.
\end{definition}

\begin{lemma}\label{lem:excision}
Let $M,H$ be as in Definition~\ref{def:excision} and let $L\ge1$.
\begin{enumerate}
\item At most $C\log^2(2+M)$ sectors are excised, and their total angular
width is at most $C\log(2+M)/H$.
\item The number of excised primitive vectors $v$ with $N(v)\le L$ is at
most
\[
 C\Bigl(\frac{\log(2+M)}H\,L^2+L\log^2(2+M)+H^2\Bigr).
\]
\item (Separation.) There is a constant $C_{\mathrm{sep}}$, depending only on $N$, such
that for every retained primitive vector $v$, every supporting
functional $\gamma$ at $v$, and every integral form $\beta$ with
$0<|\beta|\le M$,
\[
 \angle\bigl(\gamma,\{\beta,-\beta\}\bigr)\ge ce^{-C_{\mathrm{sep}}H}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:contacts}(a) the contact points in question lie on
$k_0\le C\log^2(2+M)$ rays, and each such ray meets at most two closed
sectors of level $H$; so at most $2k_0$ sectors are excised. By
Lemma~\ref{lem:contacts}(b), which applies because $\sqrt{2k_0}\le cH$
when $C_{\mathrm{exc}}$ is large, their total width is at most
$C\sqrt{2k_0}/H\le C\log(2+M)/H$.

(b) The intersection of a sector of angular width $\theta$ with the ball
$L\ball$ is convex, of area $O(\theta L^2)$ and perimeter $O(L)$, so it
contains $O(\theta L^2+L+1)$ lattice points. Summing over the $O(\log^2(2+M))$
excised sectors, and adding one primitive vector for each of the $O(H^2)$
rays of $\mathcal F_H$, gives the bound.

(c) Let $v$ lie in a retained sector $\Sigma$, with boundary rays
$R_1,R_2$, and let $\beta$ be integral with $0<|\beta|\le M$. Both
$x_\beta$ and $x_{-\beta}=-x_\beta$ are contact points of integral forms of
size at most $M$, so neither lies in the closure of $\Sigma$.

Hence, moving from $v$ to $x_\beta$ in the positive direction around the origin
one crosses one of the rays $R_1,R_2$ before reaching $x_\beta$, and moving
in the negative direction one crosses the other ray first; the same holds
for $-x_\beta$.

Since $\gamma$ is a supporting functional at a point of
the open sector $\Sigma$ and $\beta$ is a positive multiple of a
supporting functional at $x_\beta$, the monotonicity of normal directions
along $\partial\ball$ shows that the normal directions of $\gamma$ and of
$\beta$ are separated, in each of the two directions around $S^1$, by
the full closed arc of normal directions at the primitive vector spanning
the ray crossed. This primitive vector has height at most $H$, so by
Proposition~\ref{prop:turn}(a) the arc has length at least $ce^{-CH}$;
by strict convexity, the normal direction of $\gamma$, a supporting
functional at a point of the open sector, lies outside the arc. Hence
$\angle(\gamma,\beta)\ge ce^{-CH}$, and likewise
$\angle(\gamma,-\beta)\ge ce^{-CH}$; this is the claim, with
$C_{\mathrm{sep}}$ the constant $C$ of Proposition~\ref{prop:turn}(a).
\end{proof}

\section{Equal-length geodesics under a fixed rational map}\label{sec:fixed}
This section proves the following proposition, the arithmetic input of
the proof of Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:fixed}
Let $G\in\GL_2(\bQ)\setminus\cK$. Then, as $L\to\infty$,
\[
 \#\bigl\{v\in\bZ^2_\prim:\ Gv\in\bZ^2_\prim,\ N(v)=N(Gv)\le L\bigr\}=o_G(L^2).
\]
\end{proposition}

By the length formula \eqref{eq:length}, the condition $N(v)=N(Gv)$ is the equality
$m(v)=m(Gv)$ of two labels, and labels are values of integral polynomials
on the Markoff surface $a^2+b^2+c^2=3abc$ (\S\ref{sec:markoff-surface}). The proof combines a zero-one law for the $3$-adic
dynamics of $\SL_2(\bZ)$ on this surface, a rigidity statement for rational
isometries of $N$, and a count of lattice points in orbits of finite-index
subgroups of $\SL_2(\bZ)$.

\subsection{The Markoff surface and the mapping class group action}
\label{sec:markoff-surface}
For a word $w\in F_2$ there is a unique polynomial $\tau_w\in\bZ[X,Y,Z]$
such that $\tr\sigma(w)=\tau_w(\tr\sigma(x),\tr\sigma(y),\tr\sigma(xy))$
for every representation $\sigma:F_2\to\SL_2(R)$ over every commutative
ring $R$; this is the classical trace calculus of Fricke, see
\cite{Goldman}*{\S2.2}. The trace relation $X^2+Y^2+Z^2=XYZ$ expresses $\tr\sigma([x,y])=-2$ by
the Fricke identity \eqref{eq:fricke}. In the scaled coordinates $a=X/3$, $b=Y/3$, $c=Z/3$, a
change of coordinates over $\bQ$, it becomes the \emph{Markoff
surface}
\[
 \mathcal M:\quad a^2+b^2+c^2=3abc ,
\]
and we use this equation over $\bZ$ as the integral model.

The group $\operatorname{Aut}(F_2)$ acts on trace triples: an automorphism
$\phi$ sends the character of $\sigma$ to the character of $\sigma\circ\phi$,
and on the coordinates $(X,Y,Z)$ this is the polynomial map
$(\tau_{\phi(x)},\tau_{\phi(y)},\tau_{\phi(xy)})$.

By Nielsen's theorem \cite{MKS}
$\operatorname{Aut}(F_2)$ is generated by the substitutions
$(x,y)\mapsto(y,x)$, $(x,y)\mapsto(x^{-1},y)$ and $(x,y)\mapsto(xy,y)$,
which act on $(X,Y,Z)$ by $(Y,X,Z)$, $(X,Y,XY-Z)$ and $(Z,Y,YZ-X)$
respectively (we used $\tr(x^{-1}y)=XY-Z$ and $\tr(xy^2)=YZ-X$). In the
scaled coordinates these are the transposition $(a,b,c)\mapsto(b,a,c)$,
the map $(a,b,c)\mapsto(a,b,3ab-c)$, which is the \emph{Vieta involution}
in the variable $c$, and the map $(a,b,c)\mapsto(c,b,3bc-a)$. We call the
group of polynomial automorphisms of $\mathcal M$ generated by the
coordinate permutations and the Vieta involutions in the three variables the \emph{Nielsen group},
and its elements \emph{Nielsen moves}. Each Nielsen move is a polynomial map with integer
coefficients whose inverse is again a Nielsen move.

Inner automorphisms of $F_2$ act
trivially on characters, and $\operatorname{Aut}(F_2)/\operatorname{Inn}(F_2)\cong\GL_2(\bZ)$
via the action on $H_1=\bZ^2$. We obtain a \emph{right action} of
$\GL_2(\bZ)$ on $\mathcal M$ by Nielsen moves, written $P\mapsto P\ast\gamma$,
characterized by
\begin{equation}\label{eq:evaluation}
 Q_w(P\ast\gamma)=Q_{\phi(w)}(P)\qquad(w\in F_2,\ \phi\in\operatorname{Aut}(F_2)
 \text{ inducing }\gamma\text{ on }H_1),
\end{equation}
where $Q_w(a,b,c):=\tfrac13\tau_w(3a,3b,3c)$ is the scaled trace function
of $w$; it lies in $\tfrac13\bZ[a,b,c]$, and in $\bZ[a,b,c]$ when $w$ is
primitive, see \eqref{eq:Qv}. (The action is a right action because the character of
$\sigma\circ\phi\circ\psi$ is obtained by applying $\psi$ to the character
of $\sigma\circ\phi$.) The element $-I$ acts trivially, since it is induced
by $(x,y)\mapsto(x^{-1},y^{-1})$, which preserves the traces of $x$, $y$
and $xy$.

For a primitive vector $v$ we put $Q_v:=Q_{w_v}$; this is well defined
because conjugate words and inverse words have the same trace. Then
\begin{equation}\label{eq:Qv}
 Q_v\in\bZ[a,b,c],\qquad Q_v(o)=m(v)\ \text{ for }o:=(1,1,1),\qquad
 Q_v(P\ast\gamma)=Q_{\gamma v}(P)\quad(\gamma\in\GL_2(\bZ)).
\end{equation}
The integrality of $Q_v$ holds because $w_v$ is the image of $x$ under an
automorphism of $F_2$, so that $Q_v$ is the first coordinate of the
Nielsen move attached to that automorphism, a polynomial with integer
coefficients. The value at $o$ is $\tr\rho(w_v)/3=m(v)$ because $o$ is the
scaled character of $\rho$. The last formula is \eqref{eq:evaluation} for
$w=w_v$, since $\phi(w_v)$ has homology class $\gamma v$.

Finally, for $G\in\GL_2(\bQ)$ let
\[
 H_G:=\Gamma\cap G^{-1}\Gamma G=\{h\in\Gamma:\ GhG^{-1}\in\Gamma\},
\]
a subgroup of $\Gamma=\SL_2(\bZ)$ containing $-I$.

\begin{lemma}\label{lem:HG}
Let $G\in\GL_2(\bQ)$. Then $H_G$ has finite index in $\Gamma$, and the set
$\{v\in\bZ^2_\prim:Gv\in\bZ^2_\prim\}$ is $H_G$-stable and is a finite union
of $H_G$-orbits.
\end{lemma}

\begin{proof}
Choose an integer $D>0$ with $\mathbf A:=DG$ integral, and put
$\Delta=|\det\mathbf A|$. For $h\in\Gamma$ one has
$GhG^{-1}=I+\mathbf A(h-I)\operatorname{adj}(\mathbf A)/\det\mathbf A$, which
is integral if $h\equiv I\pmod\Delta$. Thus $H_G$ contains the principal
congruence subgroup $\Gamma(\Delta)$.

If $v$ is primitive with $Gv$
primitive and $h\in H_G$, then $Ghv=(GhG^{-1})(Gv)$ is primitive. For
primitive $v$, the adjugate identity $\operatorname{adj}(\mathbf A)\mathbf Av=(\det\mathbf A)v$
shows that $\gcd(\mathbf Av)$ divides $\Delta$, and $Gv=\mathbf Av/D$ is
primitive integral if and only if $\gcd(\mathbf Av)=D$; this condition
depends only on $v$ modulo $\Delta$.

Primitive vectors $v,v'$ with
$v\equiv v'\pmod\Delta$ lie in the same $\Gamma(\Delta)$-orbit: complete
$v$ to a matrix $(v\,|\,u)\in\Gamma$, then choose $u'\equiv u\pmod\Delta$
with $\det(v'\,|\,u')=1$ (possible since $\det(v'\,|\,u)\equiv1\pmod\Delta$
and $v'$ is primitive), and observe that
$(v'\,|\,u')(v\,|\,u)^{-1}\in\Gamma(\Delta)$ sends $v$ to $v'$. Hence the
set in question is a union of finitely many $\Gamma(\Delta)$-orbits.
\end{proof}

\subsection{$3$-adic points and normalized coordinates}\label{sec:3adic}
We now pass to $3$-adic points. Let
\[
 \cX:=\{(a,b,c)\in(\bZ_3^\times)^3:\ a^2+b^2+c^2=3abc\}\subset\bZ_3^3 .
\]
The base point $o=(1,1,1)$ lies in $\cX$, and $\cX$ is stable under the
Nielsen moves, since $3ab-c\equiv-c\pmod3$ is a unit when $c$ is. On
$\bZ_3^3$ we use the metric $|P-P'|_3=\max_i|P_i-P'_i|_3$. Because the
Nielsen moves and their inverses are polynomial maps with integer
coefficients, they are isometries of $\cX$ for this metric; in particular
they act on the finite sets $\cX(3^n):=\cX\bmod3^n\subset(\bZ/3^n)^3$,
compatibly with reduction. A \emph{state modulo $3^n$} of a point of
$\cX$, or of $\cX^2$, is its image in $\cX(3^n)$, or in $\cX(3^n)^2$.

The set $\cX$ is a disjoint union of the eight \emph{residue balls}
$\cX_\varepsilon=\{P\in\cX:P\equiv\varepsilon\pmod3\}$,
$\varepsilon\in\{\pm1\}^3$, each of which is nonempty by Hensel's lemma,
since $a^2+b^2+c^2\equiv0\pmod 3$ for all units and the derivative
$2c-3ab\equiv2c$ with respect to $c$ is a unit.

Fix a point
$P_\varepsilon=(a_0,b_0,c_0)$ in each ball. By the formal implicit
function theorem there is a unique power series
$c_\varepsilon\in\bZ_3[[s_1,s_2]]$ with constant term $c_0$ such that
$(a_0+s_1,b_0+s_2,c_\varepsilon(s_1,s_2))$ lies on $\mathcal M$ identically; its coefficients lie in $\bZ_3$ because the
derivative $2c_0-3a_0b_0$ is a unit.

For $s\in(3\bZ_3)^2$ the series
converges, and by the uniqueness in Hensel's lemma
$c_\varepsilon(s)$ is the unique $c\equiv c_0\pmod 3$ with $(a_0+s_1,b_0+s_2,c)\in\cX$.
Hence the \emph{normalized coordinates}
\[
 \cX_\varepsilon\longrightarrow\bZ_3^2,\qquad
 (a,b,c)\longmapsto x=\Bigl(\frac{a-a_0}3,\frac{b-b_0}3\Bigr)
\]
form a bijection, and $c=c_\varepsilon(3x_1,3x_2)$ is given by a power series in
$x$ whose coefficient of a monomial of degree $d$ lies in $3^d\bZ_3$. We
write $\bZ_3\langle x_1,\dots,x_k\rangle$ for the ring of \emph{restricted
power series}, that is, power series with coefficients in $\bZ_3$ tending to
$0$; these are exactly the power series that converge on all of $\bZ_3^k$,
and they are continuous there. Thus $c\in\bZ_3\langle x_1,x_2\rangle$.
Similarly, a product ball $\cX_\varepsilon\times\cX_{\varepsilon'}$ of
$\cX^2$ has normalized coordinates $x\in\bZ_3^4$.

\subsection{A zero-one law for analytic dynamics on orbit closures}
\label{sec:zeroone}
We use the following theorem of Strassmann~\cite{Strassmann}; see
\cite{CasselsLF}*{Chapter 4}.

\begin{quote}
\textbf{Strassmann's theorem.} Let $f(t)=\sum_{n\ge0}a_nt^n$ with
$a_n\in\bQ_3$, $a_n\to0$, and $f\ne0$. Then $f$ has only finitely many
zeros in $\bZ_3$ (at most the largest $n$ with $|a_n|_3=\max_k|a_k|_3$).
\end{quote}

\begin{lemma}[Zero-one law]\label{lem:zeroone}
Let $Z$ be a compact subset of $\bZ_3^d$ and let a finitely generated group
$J$ act on $Z$ on the right by isometries of the $3$-adic metric. Let
$z_0\in Z$, let $Y$ be the closure of the orbit $z_0\ast J$, and let
$\mu_Y$ be the probability measure on $Y$ whose image on each finite
quotient $Y(3^n):=Y\bmod3^n$ is the uniform measure. Fix a finite
generating set of $J$, and assume that for each $g$ in it there is a
continuous map $\Phi_g:\bZ_3\times Y\to Y$ with
\[
 \Phi_g(n,z)=z\ast g^n\quad(n\in\bZ_{\ge0}),\qquad
 \Phi_g(t+1,z)=\Phi_g(t,z)\ast g\quad(t\in\bZ_3).
\]
Let $F:Y\to\bZ_3$ be continuous, and assume that for every $z\in Y$ and
every $g$ in the generating set the function $t\mapsto F(\Phi_g(t,z))$ on $\bZ_3$ is
given by a power series with coefficients tending to $0$. Then
$\mu_Y(F=0)\in\{0,1\}$, and if $\mu_Y(F=0)=1$ then $F$ vanishes
identically on $Y$.
\end{lemma}

The measure $\mu_Y$ is well defined. The set $Y(3^n)$ is the finite
transitive $J$-set $z_0\ast J\bmod3^n$, and the reduction
$Y(3^{n+1})\to Y(3^n)$ is a $J$-equivariant surjection between transitive
$J$-sets; so all its fibres have the same cardinality, and the uniform
measures are compatible. Since $Y$ is the inverse limit of the $Y(3^n)$,
the uniform measures define a Borel probability measure $\mu_Y$ on $Y$. It is $J$-invariant, and it has full support
(every residue ball meeting $Y$ has positive measure).

\begin{proof}
\emph{Ergodicity.} Let $f\in L^2(\mu_Y)$ satisfy $f\circ g=f$ almost
everywhere for all $g\in J$. Its conditional expectation $f_n$ with
respect to the partition of $Y$ into residue classes modulo $3^n$ is a
function on $Y(3^n)$, and it is $J$-invariant, because $g$ permutes the
residue classes and preserves $\mu_Y$. A $J$-invariant function on the
transitive finite $J$-set $Y(3^n)$ is constant. Since the residue
partitions generate the Borel $\sigma$-algebra, $f_n\to f$ in $L^2$ by
the martingale convergence theorem, so $f$ is constant almost everywhere.

\emph{Invariance under the flows.} Fix $g$ in the generating set and
$t\in\bZ_3$, and
choose nonnegative integers $n_k\to t$ in $\bZ_3$. By uniform continuity
of $\Phi_g$ on the compact set $\bZ_3\times Y$, $\Phi_g(n_k,\cdot)\to\Phi_g(t,\cdot)$
uniformly on $Y$, so for every continuous $\psi$ on $Y$
\[
 \int_Y\psi(\Phi_g(t,z))\,d\mu_Y(z)=\lim_k\int_Y\psi(z\ast g^{n_k})\,d\mu_Y(z)
 =\int_Y\psi\,d\mu_Y .
\]
Thus $\Phi_g(t,\cdot)$ preserves $\mu_Y$.

\emph{The dichotomy.} Put $E=\{z\in Y:F(z)=0\}$, a closed set. Fix $g$ in
the generating set and $z\in Y$. By hypothesis $t\mapsto F(\Phi_g(t,z))$ is
given by a power series with coefficients tending to zero, so by
Strassmann's theorem it either vanishes identically or has finitely many
zeros in $\bZ_3$. In both cases the function
$t\mapsto1_E(\Phi_g(t+1,z))-1_E(\Phi_g(t,z))$ vanishes outside a finite
set, hence
\[
 \int_{\bZ_3}\bigl|1_E(\Phi_g(t+1,z))-1_E(\Phi_g(t,z))\bigr|\,dt=0
\]
for the Haar probability measure $dt$ on $\bZ_3$.

Integrating over $z$, using Fubini's theorem, the relation
$\Phi_g(t+1,z)=\Phi_g(t,z)\ast g$ and the invariance of $\mu_Y$ under
$\Phi_g(t,\cdot)$, we obtain
\[
 0=\int_{\bZ_3}\int_Y\bigl|1_E(\Phi_g(t,z)\ast g)-1_E(\Phi_g(t,z))\bigr|\,d\mu_Y(z)\,dt
  =\int_Y\bigl|1_E(z\ast g)-1_E(z)\bigr|\,d\mu_Y(z),
\]
that is, $\mu_Y(E\,\triangle\,E\ast g^{-1})=0$. The set of $g\in J$ with
this property is a subgroup containing the generating set, so it is all
of $J$. Hence $1_E$ is
$J$-invariant in $L^2(\mu_Y)$, and by ergodicity $\mu_Y(E)\in\{0,1\}$. If
$\mu_Y(E)=1$, then the closed set $E$ contains the support of $\mu_Y$,
which is $Y$.
\end{proof}

\subsection{Interpolation of iterates}\label{sec:interpolation}
Let $\varepsilon,\varepsilon'\in\{\pm1\}^3$ and let $x\in\bZ_3^4$ be the
normalized coordinates of the product ball
$\cX_\varepsilon\times\cX_{\varepsilon'}$ of $\cX^2$. The $p$-adic
interpolation of iterates goes back to Bell~\cites{Bell,BellCorr} and to
Bell, Ghioca and Tucker~\cite{BGT}*{Theorem 3.3}, for $p\ge5$; Cantat and
Xie~\cite{CantatXie}*{Theorem 2.4} state it in terms of $p$-adic analytic
flows. The next lemma is Poonen's interpolation
theorem~\cite{Poonen}*{Theorem 1}, which also covers $p=3$, written for the
prime $3$ in the normalization we need; we include the short proof.

\begin{lemma}\label{lem:interpolation}
Let $\gamma,\gamma'\in\GL_2(\bZ)$ and let $g:\cX^2\to\cX^2$ be the map
$g(P,P')=(P\ast\gamma,P'\ast\gamma')$. Assume that $g$ fixes every point of
$\cX^2$ modulo $9$. Then $g$ maps each product ball to itself, and in
normalized coordinates it is given by
\[
 g(x)=x+3u(x),\qquad u\in\bZ_3\langle x_1,\dots,x_4\rangle^4 .
\]
Moreover there is $\Phi_g\in\bZ_3\langle t,x_1,\dots,x_4\rangle^4$ with
$\Phi_g(n,x)=g^n(x)$ for all integers $n\ge0$, and
$\Phi_g(t+t',x)=\Phi_g(t,\Phi_g(t',x))$ for all $t,t'\in\bZ_3$. In
particular $\Phi_g(t,z)$ lies in the closure of $\{g^n(z):n\ge0\}$ for
every $z$.
\end{lemma}

\begin{proof}
We first write $g$ in normalized coordinates, which gives the first claim,
and then build $\Phi_g$ as a binomial series in the difference operator
$\Delta f=f\circ g-f$.

Since $g$ fixes all points modulo $9$, it fixes them modulo $3$ and maps
each product ball to itself. On the ball, in the unnormalized coordinates
$s=(a-a_0,b-b_0,a'-a_0',b'-b_0')\in(3\bZ_3)^4$, the map $g$ is the composite
of the implicit functions $c=c_\varepsilon(s_1,s_2)$, $c'=c_{\varepsilon'}(s_3,s_4)$, the
polynomial Nielsen moves with integer coefficients, and the projection to
the $(a,b,a',b')$ coordinates. Hence, if the image point is also written in
unnormalized coordinates, $g$ is given by a power series
$\mathbf G(s)=\sum_{d\ge0}\mathbf G_d(s)$ with coefficients in $\bZ_3$,
$\mathbf G_d$ homogeneous of degree $d$; the constant term $\mathbf G_0$,
the coordinate vector of the image of the point $(P_\varepsilon,P_{\varepsilon'})$
where $s=0$, lies in $9\bZ_3^4$ by the hypothesis. In the normalized coordinates $s=3x$,
\[
 g(x)=\frac{\mathbf G(3x)}3=\frac{\mathbf G_0}3+\mathbf G_1(x)+\sum_{d\ge2}3^{d-1}\mathbf G_d(x).
\]
The terms of degree $d\ge2$ have coefficients in $3^{d-1}\bZ_3\subset3\bZ_3$,
and the constant term lies in $3\bZ_3^4$.

The hypothesis also gives
$g(x)\equiv x\pmod3$ for every $x\in\bZ_3^4$; reducing the display modulo
$3$ shows that the linear map $\mathbf G_1$ satisfies
$\mathbf G_1(x)\equiv x\pmod 3$ for all $x\in\bZ_3^4$, so its matrix is
$\equiv I\pmod3$. Hence $g(x)-x$ has all coefficients in $3\bZ_3$, and
they tend to $0$; this is the first claim.

Let $\mathcal R=\bZ_3\langle x_1,\dots,x_4\rangle$ and define
$\Delta f:=f\circ g-f$ for $f\in\mathcal R$; composition with $g$ is
well defined on $\mathcal R$ since $g$ has coefficients in $\bZ_3$. By
Taylor's formula, $f(x+3u)-f(x)=\sum_{|\alpha|\ge1}3^{|\alpha|}(D^\alpha f)(x)u^\alpha$,
where the divided derivatives $D^\alpha f=\partial^\alpha f/\alpha!$ again
lie in $\mathcal R$. Hence $\Delta(3^r\mathcal R)\subset3^{r+1}\mathcal R$
for all $r\ge0$. Define
\[
 \Phi_g(t,x):=\sum_{k\ge0}\binom tk\,\Delta^k x,\qquad
 \binom tk=\frac{t(t-1)\cdots(t-k+1)}{k!}\in\bQ_3[t],
\]
applied to the vector $x=(x_1,\dots,x_4)$ of coordinate functions. The
polynomial $\binom tk$ has coefficients of $3$-adic valuation at least
$-v_3(k!)\ge-k/2$, while $\Delta^kx\in3^k\mathcal R^4$; so the $k$-th
term has coefficients of valuation at least $k/2$, and the series
converges in $\bZ_3\langle t,x\rangle^4$. For an integer $n\ge0$,
$\sum_{k\le n}\binom nk\Delta^k=(1+\Delta)^n$ is the operator
$f\mapsto f\circ g^n$, so $\Phi_g(n,x)=g^n(x)$.

The identity
$\Phi_g(t+t',x)=\Phi_g(t,\Phi_g(t',x))$ holds for $t,t'\in\bZ_{\ge0}$, and
both sides are continuous in $(t,t')$, so it holds on $\bZ_3^2$ by
density. The last assertion follows by continuity in $t$.
\end{proof}

\subsection{Rational isometries of the stable norm}\label{sec:rigidity}

\begin{lemma}\label{lem:rigidity}
If $G\in\GL_2(\bQ)$ satisfies $N(Gx)=N(x)$ for all $x\in\bR^2$, then
$G\in\cK$.
\end{lemma}

\begin{proof}
We show, by comparing the corner formula \eqref{eq:corner} at a primitive
vector $v$ and at the primitive vector on the ray of $Gv$, that $G$ maps
primitive vectors to primitive vectors and has determinant $\pm1$; then $G$
permutes the six primitive vectors of minimal norm, which forces
$G\in\cK$.

Put $\delta=|\det G|$ and $f(t)=\log\coth(t/2)$ for $t>0$. Since $G$ is a
linear isometry of $N$, one-sided derivatives transform by
$D_{Gh}N(Gx)=D_hN(x)$, hence $J_N(Gx;Gh)=J_N(x;h)$; and $J_N(x;h)$ depends
only on the ray through $x$, since $N$ is homogeneous.

Let $v$ be primitive and write $Gv=c_vw$ with $c_v\in\bQ_{>0}$ and $w$
primitive. Choose $D\in\bZ_{>0}$ with $\mathbf A=DG$ integral. Then
$Gv=\mathbf Av/D$ and $c_v=\gcd(\mathbf Av)/D$, and by the adjugate identity
$\gcd(\mathbf Av)$ divides $\det\mathbf A$; so $c_v$ takes only finitely
many values as $v$ ranges over $\bZ^2_\prim$. Put $l=N(v)$, so that
$N(w)=l/c_v$. For $h$ with $\det(v,h)\ne0$, the corner formula
\eqref{eq:corner} applied at $v$ and at $w$ gives
\begin{align*}
 4|\det(v,h)|f(l)&=J_N(v;h)=J_N(Gv;Gh)=J_N(w;Gh)\\
 &=4|\det(w,Gh)|f(l/c_v)=4\frac{\delta}{c_v}|\det(v,h)|f(l/c_v),
\end{align*}
using $\det(w,Gh)=\det(Gv,Gh)/c_v=(\det G/c_v)\det(v,h)$. Hence
\begin{equation}\label{eq:corner-compare}
 f(l)=\frac{\delta}{c_v}\,f\Bigl(\frac l{c_v}\Bigr)\qquad(v\in\bZ^2_\prim,\ l=N(v)).
\end{equation}

Some value $c_*$ of $c_v$ is taken for infinitely many primitive $v$, hence
along a sequence with $l=N(v)\to\infty$. Since $f(t)\sim2e^{-t}$ as
$t\to\infty$, \eqref{eq:corner-compare} gives
$e^{-l(1-1/c_*)}\to\delta/c_*$ along this sequence, which forces $c_*=1$
and then $\delta=1$.

Now \eqref{eq:corner-compare} reads $c_vf(l)=f(l/c_v)$ for every
primitive $v$, or $\varphi(l)=\varphi(l/c_v)$ with $\varphi(t)=tf(t)$. Both
$l=N(v)$ and $l/c_v=N(w)$ are norms of primitive vectors, hence at least
$2\arcosh(3/2)>1$. On $[1,\infty)$ the function $\varphi$ is strictly
decreasing: $f'(t)=-1/\sinh t$, and
\[
 f(t)=\int_t^\infty\frac{du}{\sinh u}<\int_t^\infty\frac{\cosh u}{\sinh^2u}\,du=\frac1{\sinh t},
 \qquad\text{so}\qquad
 \varphi'(t)=f(t)-\frac t{\sinh t}<\frac{1-t}{\sinh t}\le0 .
\]

Therefore $c_v=1$ for every primitive $v$: $G$ maps primitive vectors to
primitive vectors, so $G\in\operatorname{Mat}_2(\bZ)$, and $|\det G|=1$.
Thus $G\in\GL_2(\bZ)$, and it permutes the primitive vectors of minimal
norm. By Lemma~\ref{lem:dictionary}, these are the vectors of label $1$,
which form the single $\cK$-orbit $\{\pm e_1,\pm e_2,\pm(e_1+e_2)\}$ of
$e_2$ (the only sorted Markoff triple with maximum $1$ is $(1,1,1)$). A
linear map permuting this hexagon is determined by the images of $e_1$
and $e_2$; there are six choices for $Ge_1$ and then exactly two choices
for $Ge_2$ for which $Ge_1+Ge_2$ again lies in the hexagon, so the group
of such maps has order twelve and equals $\cK$.
\end{proof}

Lemma~\ref{lem:rigidity} identifies $\cK$ with the group of automorphisms
of $H_1(\mathbb T,\bZ)=\bZ^2$ induced by the isometries of $\mathbb T$. An
isometry of $\mathbb T$ maps simple closed geodesics to simple closed
geodesics of the same length, so the automorphism it induces preserves $N$
and lies in $\cK$. Conversely, $T$ normalizes $\Gamma'$, and the reflection
$z\mapsto-\bar z$ normalizes $\PSL_2(\bZ)$ and hence its commutator
subgroup $\Gamma'$; so both induce isometries of $\mathbb T$. Since
$TAT^{-1}=AB$, $TBT^{-1}=A^{-1}$ and the reflection exchanges $A$ and $B$,
the two isometries act on $H_1$ by $r^{-1}$ and $sr^{-1}$, which generate $\cK$.

\begin{lemma}\label{lem:dense-directions}
Let $J\le\Gamma$ be a subgroup of finite index and $v'\in\bZ^2_\prim$. The
directions of the vectors in the orbit $Jv'$ are dense in $\bR\mathbb P^1$.
\end{lemma}

\begin{proof}
Let $u$ be primitive, $\gamma_u\in\Gamma$ with $\gamma_ue_1=u$, and
$p_u=\gamma_uT\gamma_u^{-1}$; then $p_ux=x+\det(u,x)\,u$ for all $x$.
Since $J$ has finite index, $p_u^k\in J$ for some $k\ge1$, and
$p_u^{kn}v'=v'+kn\det(u,v')\,u$ converges in direction to $u$ as
$n\to\infty$ if $\det(u,v')\ne0$; if $\det(u,v')=0$ the direction of $u$ is
that of $v'$ itself. Hence every rational direction is a limit of
directions of $Jv'$, and rational directions are dense.
\end{proof}

\subsection{Counting lattice points in cusp orbits}\label{sec:cuspcount}
For a subgroup $U\le\Gamma$ of finite index and $v\in\bZ^2_\prim$, choose
$\gamma_v\in\Gamma$ with $\gamma_ve_1=v$. The
stabilizer of $v$ in $\Gamma$ is $\{\gamma_vT^k\gamma_v^{-1}:k\in\bZ\}$, and
the \emph{cusp width} of $v$ relative to $U$ is the least integer
$\omega(v;U)\ge1$ with $\gamma_vT^{\omega(v;U)}\gamma_v^{-1}\in U$; it does not depend on
the choice of $\gamma_v$. We use the following asymptotic count.

\begin{theorem}[after Burrin--Nevo--R\"uhr--Weiss]\label{thm:cuspcount}
Let $U\le\Gamma$ be a subgroup of finite index containing $-I$, let
$v\in\bZ^2_\prim$, and let $\Omega\subset\bR^2$ be a
bounded star-shaped set with respect to the origin whose radial function
is piecewise Lipschitz. Then, as $L\to\infty$,
\begin{equation}\label{eq:cuspcount}
 \#\bigl(Uv\cap L\Omega\bigr)=\frac{\omega(v;U)}{[\Gamma:U]}\,\frac{\area(\Omega)}{\zeta(2)}\,L^2
 +o_{U,v,\Omega}(L^2).
\end{equation}
\end{theorem}

The counting theorem \cite{BNRW}*{Theorem 2.7} states, for any non-uniform lattice
$\Gamma_0\subset\SL_2(\bR)$, any discrete orbit
$\Gamma_0v\subset\bR^2\setminus\{0\}$ and any $\Omega$ as above, that
$\#(\Gamma_0v\cap L\Omega)=C_{\Gamma_0,v,\Omega}L^2+O_{\Gamma_0,v,\Omega,\varepsilon}(L^{q+\varepsilon})$
for every $\varepsilon>0$, with an exponent $q<2$ that depends only on the spectral gap of $\Gamma_0$. A subgroup $U$
of finite index in $\Gamma$ is a non-uniform lattice in $\SL_2(\bR)$, and
its orbit $Uv$ is discrete, so the theorem applies to $U$.

The form of the constant in \eqref{eq:cuspcount} comes from the proof of
that theorem in \cite{BNRW}*{\S5.2}. There the orbit map
$g\mapsto gv$ carries the elements of $U$ lying in a region of
$\SL_2(\bR)$, built from $L\Omega$ and a fundamental domain of
$U\cap\Stab(v)$ in $\Stab_{\SL_2(\bR)}(v)$, bijectively onto
$Uv\cap L\Omega$ \cite{BNRW}*{Lemma 5.7}. The counting theorem of
Gorodnik and Nevo, quoted as \cite{BNRW}*{Theorem 5.6}, shows that the
number of these elements is asymptotic to the Haar measure of that region divided by the
Haar measure of $U\backslash\SL_2(\bR)$.

Hence the leading constant is the
Lebesgue measure of $\Omega$ times
\[
 \frac{\text{Haar measure of a fundamental domain of }U\cap\Stab(v)
       \text{ in }\Stab_{\SL_2(\bR)}(v)\cong\bR}
      {\text{Haar measure of }U\backslash\SL_2(\bR)},
\]
and replacing $U$ by $\Gamma$ divides the numerator by $\omega(v;U)$ and the
denominator by $[\Gamma:U]$. The absolute normalization is fixed by the
case $U=\Gamma$, $v=e_1$, where $\Gamma e_1=\bZ^2_\prim$ and the number of
primitive vectors in $L\Omega$ is $\area(\Omega)L^2/\zeta(2)+O_\Omega(L\log L)$.

We apply the theorem with $\Omega=\ball$, whose radial function
$\theta\mapsto1/N(\cos\theta,\sin\theta)$ is Lipschitz, for fixed $U$
and $v$, and use the error term only in the form $o(L^2)$.

\subsection{Proof of Proposition~\ref{prop:fixed}}\label{sec:proof-fixed}
Let $G\in\GL_2(\bQ)\setminus\cK$. By Lemma~\ref{lem:HG} it
suffices to prove, for one $H_G$-orbit $H_Gv_0$ with $Gv_0=:w_0$ primitive,
that
\begin{equation}\label{eq:orbit-goal}
 \#\{v\in H_Gv_0:\ N(v)=N(Gv)\le L\}=o_{G,v_0}(L^2).
\end{equation}

\emph{The paired action.} For $z=(P,P')\in\cX^2$ and $h\in H_G$ define
\[
 z\star h:=\bigl(P\ast h,\ P'\ast GhG^{-1}\bigr).
\]
This is a right action of $H_G$ on $\cX^2$ by isometries, since
$GhG^{-1}\in\Gamma$ for $h\in H_G$. Let
\[
 J:=\{h\in H_G:\ z\star h\equiv z\pmod 9\text{ for all }z\in\cX^2\},
\]
the kernel of the induced action of $H_G$ on the finite set $\cX(9)^2$. It is
a normal subgroup of finite index in $H_G$, it contains $-I$, and it is
finitely generated.

Since $J$ is normal in $H_G$, the orbit $H_Gv_0$ is the
finite union of the $J$-orbits $Jh_iv_0=h_iJv_0$, $h_i$ running over
representatives of $J\backslash H_G$; so it suffices to prove
\eqref{eq:orbit-goal} with $H_Gv_0$ replaced by $h_0Jv_0$ for a fixed
$h_0\in H_G$.

Define
\[
 z_0:=\bigl(o\ast h_0,\ o\ast Gh_0G^{-1}\bigr)\in\cX^2,\qquad
 F(P,P'):=Q_{v_0}(P)-Q_{w_0}(P')\in\bZ[a,b,c,a',b',c'].
\]
For $j\in J$, the properties \eqref{eq:Qv} of the polynomials $Q_v$ give
\begin{equation}\label{eq:pair-eval}
 F\bigl(z_0\star j\bigr)
 =Q_{h_0jv_0}(o)-Q_{(Gh_0jG^{-1})w_0}(o)
 =m(h_0jv_0)-m(Gh_0jv_0),
\end{equation}
where $Gh_0jG^{-1}\in\Gamma$ because $h_0j\in H_G$. By the length formula \eqref{eq:length},
$F(z_0\star j)=0$ if and only if $N(v)=N(Gv)$ for $v=h_0jv_0$.

\emph{The zero-one law applies.} Let $Y\subset\cX^2$ be the closure of
$z_0\star J$ and $\mu_Y$ the measure of Lemma~\ref{lem:zeroone}. Fix a
finite generating set of $J$. For each $j$ in it, the map
$g_j:z\mapsto z\star j$ fixes every point of $\cX^2$ modulo $9$, so
Lemma~\ref{lem:interpolation} provides, on each product ball, a restricted
power series $\Phi_{g_j}(t,x)$ interpolating the iterates of $g_j$. This
series is continuous, and $\Phi_{g_j}(t,z)\in Y$ for $z\in Y$ because $Y$ is closed
and $J$-stable.

For $z\in Y$ the function $t\mapsto F(\Phi_{g_j}(t,z))$ is obtained by
substituting the restricted power series
$\Phi_{g_j}(t,z)\in\bZ_3\langle t\rangle^4$ into the polynomial $F$, whose
variables $c,c'$ are themselves restricted power series in the normalized
coordinates; so it lies in $\bZ_3\langle t\rangle$. Thus
Lemma~\ref{lem:zeroone} applies, and $\mu_Y(F=0)\in\{0,1\}$.

If $\mu_Y(F=0)=1$, then $F$ vanishes on $Y\supset z_0\star J$, so by
\eqref{eq:pair-eval} $N(Gv)=N(v)$ for every $v$ in the orbit $h_0Jv_0$. By
Lemma~\ref{lem:dense-directions} the directions of these $v$ are dense in
$\bR\mathbb P^1$; since $N\circ G$ and $N$ are continuous and homogeneous,
$N(Gx)=N(x)$ for all $x\in\bR^2$, and Lemma~\ref{lem:rigidity} gives
$G\in\cK$, a contradiction. Therefore $\mu_Y(F=0)=0$, and since the
closed sets $\{F\equiv0\bmod3^n\}$ decrease to $\{F=0\}$,
\begin{equation}\label{eq:localnull}
 \mu_Y\bigl(F\equiv0\pmod{3^n}\bigr)\longrightarrow0\qquad(n\to\infty).
\end{equation}

\emph{From states to cusp orbits.} Fix $n\ge1$ and let
\[
 S:=\{j\in J:\ z_0\star j\equiv z_0\pmod{3^n}\},
\]
the stabilizer in $J$ of the state of $z_0$ modulo $3^n$; it has finite
index in $J$ and contains $-I$. The map $Sj\mapsto z_0\star j\bmod3^n$
identifies the finite set $Y(3^n)$ of states of $Y$ with the set
$S\backslash J$ of cosets $Sj$, as right $J$-sets, and $\mu_Y$ induces the
uniform measure on $S\backslash J$. Let $\mathcal E\subset S\backslash J$ be
the set of cosets $Sj$ with $F(z_0\star j)\equiv0\pmod{3^n}$; this
condition depends only on the state, so $\mathcal E$ is well defined, and
\begin{equation}\label{eq:E-measure}
 \frac{|\mathcal E|}{[J:S]}=\mu_Y\bigl(F\equiv0\pmod{3^n}\bigr).
\end{equation}

Choose $\gamma_0\in\Gamma$ with $\gamma_0e_1=v_0$, let
$\omega=\omega(v_0;J)$ be the cusp width of $v_0$ relative to $J$, and put
$p=\gamma_0T^{\omega}\gamma_0^{-1}\in J$. Then $\Stab_J(v_0)=\langle p\rangle$,
since $\Stab_\Gamma(v_0)=\{\gamma_0T^k\gamma_0^{-1}\}$. The element $p$
fixes $v_0$ and $GpG^{-1}$ fixes $w_0$, so \eqref{eq:pair-eval} gives
$F(z_0\star jp)=F(z_0\star j)$ for all $j$: the function
$j\mapsto F(z_0\star j)$ is invariant under right multiplication by $p$.
Consequently $\mathcal E$ is a union of orbits of the right action of
$\langle p\rangle$ on $S\backslash J$; we call these orbits \emph{cycles}
and write $\ell(Sj)$ for the length of the cycle through $Sj$.

The map $j\mapsto h_0jv_0$ from $J$ onto the orbit $h_0Jv_0$ has fibres
the cosets $j\langle p\rangle$, and the double cosets $Sj\langle p\rangle$
partition $J$. The double coset of $j$ corresponds to the cycle through
$Sj$, and its image under this map is the set
\[
 h_0Sj\langle p\rangle v_0=h_0Sjv_0=U_S\,v_j,\qquad
 U_S:=h_0Sh_0^{-1},\quad v_j:=h_0jv_0 ,
\]
the orbit of $v_j$ under the finite-index subgroup $U_S\le\Gamma$, which
contains $-I$ and has index $[\Gamma:U_S]=[\Gamma:J][J:S]$.

We compute the cusp width of $v_j$ relative to $U_S$. Since
$v_j=h_0j\gamma_0e_1$, it is the least $k\ge1$ with
$h_0j\gamma_0T^k\gamma_0^{-1}j^{-1}h_0^{-1}\in h_0Sh_0^{-1}$, that is, with
$j(\gamma_0T^k\gamma_0^{-1})j^{-1}\in S$. As $S\subset J$ and $j\in J$, this
forces $\gamma_0T^k\gamma_0^{-1}\in J$, that is, $\omega\mid k$; for
$k=\omega k'$ the condition becomes $jp^{k'}j^{-1}\in S$, that is
$Sjp^{k'}=Sj$, which holds exactly when $\ell(Sj)$ divides $k'$. Hence
\begin{equation}\label{eq:width-cycle}
 \omega(v_j;U_S)=\omega\cdot\ell(Sj).
\end{equation}

\emph{Conclusion.} Let $v=h_0jv_0$ satisfy $N(v)=N(Gv)\le L$. Then
$F(z_0\star j)=0$, so $Sj\in\mathcal E$, and $v\in U_Sv_j$. Choosing one
representative $j$ for each cycle contained in $\mathcal E$, we obtain
\[
 \#\{v\in h_0Jv_0:\ N(v)=N(Gv)\le L\}
 \le\sum_{\text{cycles in }\mathcal E}\#\bigl(U_Sv_j\cap L\ball\bigr).
\]

By Theorem~\ref{thm:cuspcount} and \eqref{eq:width-cycle}, each term is
\[
 \frac{\omega\,\ell(Sj)}{[\Gamma:J][J:S]}\,\frac{\area(\ball)}{\zeta(2)}\,L^2+o_{U_S,v_j}(L^2),
\]
and the cycle lengths add up to $|\mathcal E|$. With \eqref{eq:E-measure},
\[
 \limsup_{L\to\infty}\frac1{L^2}\#\{v\in h_0Jv_0:\ N(v)=N(Gv)\le L\}
 \le\frac{\omega}{[\Gamma:J]}\frac{\area(\ball)}{\zeta(2)}\,
   \mu_Y\bigl(F\equiv0\pmod{3^n}\bigr)
\]
for every $n$. Letting $n\to\infty$ and using the decay \eqref{eq:localnull} proves
the bound \eqref{eq:orbit-goal} for the orbit $h_0Jv_0$, and Proposition~\ref{prop:fixed}
follows by summing over the finitely many orbits. \qed

\section{Collision pairs lie on rational graphs}\label{sec:graphs}
From now on we work inside the sector $\sect$ of \S\ref{sec:dictionary}
and with a large length $L$. Recall that a \emph{collision pair} is an ordered
pair $(v,w)$ of distinct primitive vectors of $\sect$ with $N(v)=N(w)\le L$, and
that its \emph{collision vector} is $z=(v,w)\in\bZ^4$. If $w=kv$ with
$k\in\cK$, then $w=v$ by Lemma~\ref{lem:dictionary}(b); so the two members
of a collision pair are never related by an element of $\cK$.

Throughout this section and the next, $\kappa$ and $C_{\mathrm{sep}}$ denote the
constants of Proposition~\ref{prop:turn}(b) and Lemma~\ref{lem:excision}(c),
and $C_{\mathrm{exc}}$ the constant of Definition~\ref{def:excision}.

\subsection{The rank reduction}
Fix a parameter $A_0\ge1$ and put
\begin{equation}\label{eq:B0}
 B_0:=\max\Bigl\{A_0,\ \frac{C_{\mathrm{sep}}A_0+4}{\kappa}\Bigr\},
 \qquad\text{so that}\qquad \kappa B_0\ge C_{\mathrm{sep}}A_0+4 ;
\end{equation}
define the \emph{coarse level} $H_{\mathrm c}$, the \emph{fine level} $H_{\mathrm f}$ and
the \emph{normal bound} $M_1$ by
\[
 H_{\mathrm c}:=\lceil A_0\log(2+L)\rceil,\qquad
 H_{\mathrm f}:=\lceil B_0\log(2+L)\rceil,\qquad
 M_1:=C_1L^3 ,
\]
where $C_1$ is the constant appearing in \eqref{eq:normal-size} below. If
$A_0$ is sufficiently large, then $H_{\mathrm c}\ge C_{\mathrm{exc}}\log(2+M_1)$ for
all $L\ge1$, so the $(M_1,H_{\mathrm c})$-excision of Definition~\ref{def:excision}
is defined.

We call a primitive vector of $\sect$ with $N\le L$
\emph{deleted} if it is excised by the $(M_1,H_{\mathrm c})$-excision or lies on a
ray of the fan $\mathcal F_{H_{\mathrm f}}$, and \emph{retained} otherwise. A
collision pair is retained if both its members are.

\begin{lemma}\label{lem:ranktwo}
Let $A_0$ be sufficiently large.
\begin{enumerate}
\item The number of deleted vectors is at most $CL^2/A_0+C_{A_0}L\log^2L$,
with $C$ independent of $A_0$.
\item If $L$ is sufficiently large in terms of $A_0$, then for every
ordered pair $(\Sigma,\Sigma')$ of Farey sectors of level
$H_{\mathrm f}$, the collision vectors of the retained collision pairs
$(v,w)\in\Sigma\times\Sigma'$ span a subspace of $\bR^4$ of dimension at
most two.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:excision}(b), the $(M_1,H_{\mathrm c})$-excision deletes at
most
\[
 C\,\frac{\log(2+M_1)}{H_{\mathrm c}}\,L^2+CL\log^2(2+M_1)+CH_{\mathrm c}^2
\]
vectors, and
$\log(2+M_1)\le C\log(2+L)$, so this is at most $CL^2/A_0+C_{A_0}L\log^2L$.
The rays of $\mathcal F_{H_{\mathrm f}}$ carry at most $CH_{\mathrm f}^2\le C_{A_0}\log^2L$
primitive vectors.

(b) Fix $(\Sigma,\Sigma')$. Let $\lambda_\Sigma$ be the inward supporting
functional at one boundary vector of $\Sigma$, as in
Proposition~\ref{prop:turn}(b), and similarly $\lambda_{\Sigma'}$. For a
primitive $v\in\Sigma$ with $N(v)\le L$ choose a supporting functional
$\gamma$ at $v$; then $N(v)=\gamma(v)$ and
$|\gamma-\lambda_\Sigma|\le Ce^{-\kappa H_{\mathrm f}}$ by
Proposition~\ref{prop:turn}(b), so
\begin{equation}\label{eq:eta}
 |N(v)-\lambda_\Sigma(v)|\le|\gamma-\lambda_\Sigma|\,|v|\le\eta:=CLe^{-\kappa H_{\mathrm f}},
\end{equation}
using $|v|\le N(v)/c\le CL$. The same holds for $w\in\Sigma'$ with
$\lambda_{\Sigma'}$.

Consider the linear form
\[
 \ell:=(\lambda_\Sigma,-\lambda_{\Sigma'})\ \text{ on }\bR^4,\qquad
 \ell(v,w)=\lambda_\Sigma(v)-\lambda_{\Sigma'}(w).
\]
Its norm satisfies $c\le|\ell|\le C$. If $z=(v,w)$ is the collision
vector of a retained collision pair in $\Sigma\times\Sigma'$, then
$N(v)=N(w)$ and \eqref{eq:eta} give
\begin{equation}\label{eq:ell-small}
 |z|\le CL,\qquad|\ell(z)|\le2\eta .
\end{equation}

\emph{Dimension four is impossible.} Suppose $z_1,\dots,z_4$ are linearly
independent collision vectors as above. Their determinant is a nonzero
integer. Write $z_i=t_i\hat\ell+z_i^\perp$ with $\hat\ell=\ell/|\ell|$
(viewing $\ell$ as a vector of $\bR^4$), $t_i=\ell(z_i)/|\ell|$ and
$z_i^\perp\perp\hat\ell$. In the expansion of the determinant by
multilinearity, the term with no factor $\hat\ell$ vanishes because the
$z_i^\perp$ lie in a three-dimensional space, and so do the terms with two
or more factors $\hat\ell$. Each of the four remaining terms is bounded by
$|t_i|$ times a three-dimensional volume of vectors of norm at most $CL$.
Hence
\[
 1\le|\det(z_1,\dots,z_4)|\le4\cdot\frac{2\eta}{|\ell|}(CL)^3\le CL^4e^{-\kappa H_{\mathrm f}}.
\]
Since $e^{-\kappa H_{\mathrm f}}\le(2+L)^{-\kappa B_0}$ and $\kappa B_0>4$ by
\eqref{eq:B0}, this is impossible for large $L$.

\emph{Dimension three is impossible.} Suppose the span $W$ of the
collision vectors is three-dimensional. Since $W$ is spanned by integral
vectors, it has a primitive integral normal vector $\nu=(\alpha,\beta)$,
$\alpha,\beta\in\bZ^2$, unique up to sign. Choose linearly independent
collision vectors $z_1,z_2,z_3\in W$. Under the identification
$\Lambda^3\bR^4\cong\bR^4$, the exterior product $z_1\wedge z_2\wedge z_3$
is an integral vector orthogonal to $W$, hence a nonzero integer multiple
of $\nu$. Therefore the three-dimensional volume $\operatorname{vol}_3(z_1,z_2,z_3)$
is at least $|\nu|$, while it is at most $(CL)^3$; so
\begin{equation}\label{eq:normal-size}
 |\nu|\le C_1L^3=M_1 .
\end{equation}

Every $z\in W$ can be written $z=\sum c_iz_i$, and by Cramer's rule
\[
 |c_i|\le|z|\,\frac{\operatorname{vol}_2(z_k,z_m)}{\operatorname{vol}_3(z_1,z_2,z_3)}\le\frac{|z|(CL)^2}{|\nu|},
 \qquad\{k,m\}=\{1,2,3\}\setminus\{i\}.
\]
With
\eqref{eq:ell-small} this gives
\begin{equation}\label{eq:ell-on-W}
 |\ell(z)|\le\varepsilon|\ell|\,|z|\quad(z\in W),\qquad
 \varepsilon:=\frac{CL^3e^{-\kappa H_{\mathrm f}}}{|\nu|}\le CL^3e^{-\kappa H_{\mathrm f}}.
\end{equation}

Decompose $\ell=\ell_W+\ell_\perp$ with $\ell_W\in W$ and
$\ell_\perp\in\bR\nu$; then $|\ell_W|\le\varepsilon|\ell|$, so the angle
between $\ell$ and the line $\bR\nu$ is at most $\pi\varepsilon/2$, and
$\nu/|\nu|=\pm\ell/|\ell|+O(\varepsilon)$ in $\bR^4$. Comparing second
blocks gives
\[
 \frac{\beta}{|\nu|}=\mp\frac{\lambda_{\Sigma'}}{|\ell|}+O(\varepsilon).
\]
Since $|\lambda_{\Sigma'}|/|\ell|\ge c$ and $\varepsilon\to0$ as
$L\to\infty$ (because $\kappa B_0>3$), for large $L$ we obtain $\beta\ne0$,
$|\beta|\ge c|\nu|$, and
\begin{equation}\label{eq:beta-angle}
 \angle\bigl(\lambda_{\Sigma'},\{\beta,-\beta\}\bigr)\le C\varepsilon\le CL^3e^{-\kappa H_{\mathrm f}}.
\end{equation}

Now let $w\in\Sigma'$ be the second member of one of the retained
collision pairs spanning $W$, and let $\gamma$ be a supporting functional
at $w$. By Proposition~\ref{prop:turn}(b), $|\gamma-\lambda_{\Sigma'}|\le Ce^{-\kappa H_{\mathrm f}}$,
so by \eqref{eq:beta-angle} $\angle(\gamma,\{\beta,-\beta\})\le CL^3e^{-\kappa H_{\mathrm f}}$.
On the other hand $\beta$ is a nonzero integral form with
$|\beta|\le|\nu|\le M_1$, and $w$ is retained by the $(M_1,H_{\mathrm c})$-excision,
so Lemma~\ref{lem:excision}(c) gives
$\angle(\gamma,\{\beta,-\beta\})\ge ce^{-C_{\mathrm{sep}}H_{\mathrm c}}$. Combining the two bounds gives
\[
 ce^{-C_{\mathrm{sep}}H_{\mathrm c}}\le CL^3e^{-\kappa H_{\mathrm f}},\qquad\text{that is,}\qquad
 (2+L)^{\kappa B_0-C_{\mathrm{sep}}A_0-3}\le C ,
\]
which contradicts the choice \eqref{eq:B0} of $B_0$ for large $L$. Hence $\dim W\le2$.
\end{proof}

\subsection{Graph pieces, degenerate pieces, and two complexity bounds}
\label{sec:pieces}
Keep the notation of Lemma~\ref{lem:ranktwo}, and let $L$ be large enough
for Lemma~\ref{lem:ranktwo}(b). Fix an ordered pair
$(\Sigma,\Sigma')$ of sectors of level $H_{\mathrm f}$, let $W\subset\bR^4$ be the
span of the collision vectors of the retained collision pairs in
$\Sigma\times\Sigma'$, a rational subspace of dimension at most two, and
let $\pi_1,\pi_2:\bR^4\to\bR^2$ be the two coordinate projections. There
are three cases.

\begin{enumerate}
\item[(a)] Suppose $\dim W\le1$. Two proportional collision vectors $(v,w)$ and
$t(v,w)$ with $v,tv$ primitive in $\sect$ have $t=1$; so there is at most
one retained collision pair in $\Sigma\times\Sigma'$.
\item[(b)] Suppose $\dim W=2$ and one of $\pi_1(W)$, $\pi_2(W)$ is a line. Say
$\pi_1(W)$ is a line; it contains at most one primitive vector $v$ of
$\sect$, and the partners $w$ of $v$ lie on the curve $\{N=N(v)\}$. The
unit squares centred at the lattice points of this curve are disjoint and
contained in the region $\{N(v)-C\le N\le N(v)+C\}$, which has area
$O(L+1)$. Hence there are at most $C(L+1)$ retained collision pairs in
$\Sigma\times\Sigma'$. The same bound holds if $\pi_2(W)$ is a line.
\item[(c)] Suppose $\dim W=2$ and both projections are two-dimensional. Then $W$
is the graph of the linear map $G=\pi_2\circ(\pi_1|_W)^{-1}$, which lies
in $\GL_2(\bQ)$ because $W$ is rational, and every retained collision pair
in $\Sigma\times\Sigma'$ has the form $(v,Gv)$. We then call the set of
these pairs the \emph{graph piece} of $(\Sigma,\Sigma')$ and
$G=G_{\Sigma,\Sigma'}$ its matrix; $G\notin\cK$ by the remark at the
beginning of the section.
\end{enumerate}

In cases (a) and (b) we speak of a \emph{degenerate piece}. The fan of
level $H_{\mathrm f}$ has $O(H_{\mathrm f}^2)$ sectors, hence $O(H_{\mathrm f}^4)=O_{A_0}(\log^4L)$
ordered sector pairs; so
\begin{equation}\label{eq:degenerate}
 \text{the degenerate pieces contain }O_{A_0}(L\log^4L)=o_{A_0}(L^2)
 \text{ retained collision pairs in total.}
\end{equation}

For $G\in\GL_2(\bQ)$ we define the \emph{input lattice} and the
\emph{output lattice}
\[
 \Lambda_{\rm in}(G):=\bZ^2\cap G^{-1}\bZ^2,\qquad
 \Lambda_{\rm out}(G):=G\Lambda_{\rm in}(G)=\bZ^2\cap G\bZ^2 ;
\]
thus $\Lambda_{\rm in}(G)$ is the set of integral $v$ with $Gv$ integral,
and both lattices have finite index in $\bZ^2$. We write
\[
 I_{\rm in}(G):=[\bZ^2:\Lambda_{\rm in}(G)],\qquad
 I_{\rm out}(G):=[\bZ^2:\Lambda_{\rm out}(G)],\qquad
 I(G):=\max\{I_{\rm in}(G),I_{\rm out}(G)\}
\]
for the two indices and the \emph{index} of $G$, $h(G):=\max_{i,k}|G_{ik}|$
for its \emph{entry height}, and $q(G)$ for the least positive integer
with $q(G)G$ integral.

\begin{lemma}\label{lem:indices}
Let $G\in\GL_2(\bQ)$ and $R\ge1$.
\begin{enumerate}
\item Let $\mathcal P$ be a set of pairs $(v,Gv)$ with
$v\in\Lambda_{\rm in}(G)$, $|v|\le R$ and $|Gv|\le R$, and assume that
$\mathcal P$ contains two pairs whose first members are linearly
independent. Then $|\mathcal P|\le CR^2/I(G)$.
\item The integer $q(G)$ divides $I_{\rm in}(G)$, and
$|\det G|=I_{\rm out}(G)/I_{\rm in}(G)$; in particular $|\det G|\le I(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(v_1,Gv_1),(v_2,Gv_2)\in\mathcal P$ with $v_1,v_2$ independent.
The lattice $\Lambda_{\rm in}(G)$ contains the lattice spanned by
$v_1,v_2$, whose covering radius is at most $|v_1|+|v_2|\le2R$; so the
covering radius of $\Lambda_{\rm in}(G)$ is at most $2R$, and its Voronoi
cells have diameter at most $4R$. The Voronoi cells centred at the first
members $v$ of the pairs in $\mathcal P$ are pairwise disjoint, have area
$I_{\rm in}(G)$, and lie in the disc of radius $5R$; hence
$|\mathcal P|\le25\pi R^2/I_{\rm in}(G)$.

The same argument with the second members $Gv\in\Lambda_{\rm out}(G)$,
which include the independent vectors $Gv_1,Gv_2$, gives
$|\mathcal P|\le25\pi R^2/I_{\rm out}(G)$.

(b) The index $n=I_{\rm in}(G)$ annihilates
$\bZ^2/\Lambda_{\rm in}(G)$, so $n\bZ^2\subset\Lambda_{\rm in}(G)$ and
$nG\bZ^2\subset\bZ^2$; thus $nG$ is integral and $q(G)\mid n$. The
determinant identity expresses that $G$ multiplies covolumes by
$|\det G|$.
\end{proof}

\begin{lemma}\label{lem:height}
Let $G\in\GL_2(\bQ)$ with $h(G)>10(1+|\det G|)$. Then the set of lines
\[
 \{\bR x:\ x\in\bR^2\setminus\{0\},\ N(Gx)=N(x)\}
\]
has exactly two elements.
In particular, at most two primitive vectors $v\in\sect$ satisfy
$N(Gv)=N(v)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the case $|\tr M|>1+\det M$.} Let $M$ be a real $2\times2$ matrix with $\det M>0$ and
$|\tr M|>1+\det M$. Then $N(Mx)=N(x)$ holds for exactly two directions
$x$. Indeed, the discriminant $(\tr M)^2-4\det M>(1-\det M)^2\ge0$ shows
that $M$ has two distinct real eigenvalues of the same sign. Replacing $M$
by $-M$, which changes neither $\det M$ nor the equation since $N$ is even,
we may take them positive, $\lambda_1>\lambda_2>0$. Then
$\lambda_1+\lambda_2>1+\lambda_1\lambda_2$ means
$(\lambda_1-1)(1-\lambda_2)>0$, so $\lambda_1>1>\lambda_2$.

Let $x_1,x_2$ be eigenvectors for $\lambda_1,\lambda_2$. On the
eigenlines, $N(Mx_1)=\lambda_1N(x_1)\ne N(x_1)$ and
$N(Mx_2)=\lambda_2N(x_2)\ne N(x_2)$. Every other direction is represented
by $\varepsilon tx_1+x_2$ with $t>0$ and $\varepsilon=\pm1$.

Fix $\varepsilon$ and put $f(t):=N(\varepsilon tx_1+x_2)$, a positive, strictly
convex, locally Lipschitz function of $t\ge0$ with $f(t)/t\to N(x_1)$ as
$t\to\infty$; let $t_*\ge0$ be its minimizer. With
$k:=\lambda_1/\lambda_2>1$ the equation
$N(M(\varepsilon tx_1+x_2))=N(\varepsilon tx_1+x_2)$ reads $F(t)=0$ with
\[
 F(t):=\lambda_2f(kt)-f(t).
\]
For $t\le t_*/k$ we have $t\le kt\le t_*$, so $f(kt)\le f(t)$ and
$F(t)\le(\lambda_2-1)f(t)<0$. For almost every $t>t_*/k$ we have
$F'(t)=\lambda_1f'(kt)-f'(t)>0$: if $t\le t_*$ then $f'(t)\le0<f'(kt)$,
and if $t>t_*$ then $f'(kt)\ge f'(t)>0$ because $f'$ is nondecreasing, so
$F'(t)\ge(\lambda_1-1)f'(t)>0$. Hence $F$ is strictly increasing on
$[t_*/k,\infty)$, with $F(t_*/k)<0$ and $F(t)/t\to(\lambda_1-1)N(x_1)>0$.
So $F$ has exactly one zero for each $\varepsilon$, and $N(Mx)=N(x)$ has
exactly two solution directions.

\emph{Step 2: reduction to Step 1.} Let $G$ be as in the lemma. If $\det G<0$, replace $G$ by
$M:=sG$, where $s=\left(\begin{smallmatrix}-1&1\\0&1\end{smallmatrix}\right)$ is the generator of $\cK$ of determinant $-1$;
since $N\circ s=N$ this does not change the solution set, and
$h(G)\le2h(M)$ because $G=sM$ and $s$ has entries in $\{0,\pm1\}$ with at
most two nonzero entries per row. Otherwise put $M:=G$.

Write
$M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$,
$\delta:=\det M>0$, $\sigma:=\tr M=a+d$ and $\tau:=\tr(rM)=c-b+d$, where
$r=\left(\begin{smallmatrix}0&1\\-1&1\end{smallmatrix}\right)$ is the generator of $\cK$ of order six; then
$\tr(r^2M)=\tau-\sigma$, and $M$, $rM$, $r^2M$ all have determinant
$\delta$ and the same solution set, since $N\circ r=N$.

If one of
$|\sigma|,|\tau|,|\tau-\sigma|$ exceeds $1+\delta$, Step 1 applies to the
corresponding matrix and we are done. Otherwise
$|\sigma|,|\tau|\le1+\delta$. Substituting $a=\sigma-d$ and $c=\tau+b-d$
into $\delta=ad-bc$ gives
\[
 b^2-bd+d^2=\sigma d-\tau b-\delta\le(1+\delta)(|b|+|d|)
 \le\sqrt2\,(1+\delta)\,|(b,d)|,
\]
and $b^2-bd+d^2\ge|(b,d)|^2/2$, so $|(b,d)|\le2\sqrt2\,(1+\delta)$. Then
\[
 |a|\le|\sigma|+|d|\le(1+2\sqrt2)(1+\delta),\qquad
 |c|\le|\tau|+|b|+|d|\le(1+\delta)+\sqrt2\,|(b,d)|\le5(1+\delta),
\]
so $h(M)\le5(1+\delta)$ and $h(G)\le10(1+\delta)=10(1+|\det G|)$, contrary
to the hypothesis. Hence the first case occurs.
\end{proof}

\subsection{Summary of the reduction}
We apply Lemmas~\ref{lem:indices} and \ref{lem:height} to the graph pieces
of the $O_{A_0}(\log^4L)$ sector pairs of level $H_{\mathrm f}$. A graph piece
contains two pairs with independent first members (its collision vectors
span a plane), and every pair $(v,Gv)$ in it satisfies $|v|,|Gv|\le CL$; so by
Lemma~\ref{lem:indices}(a) it contains at most $CL^2/I(G)$ pairs. Hence the
graph pieces with $I(G)>(\log L)^5$ contain $O_{A_0}(L^2/\log L)$ retained
collision pairs in total. By Lemma~\ref{lem:height}, a graph piece with
$h(G)>10(1+|\det G|)$ contains at most two pairs, so these pieces contain
$O_{A_0}(\log^4L)$ pairs in total. Together with the bound \eqref{eq:degenerate} for the
degenerate pieces we conclude:
\begin{equation}\label{eq:initialgraphs}
 \begin{minipage}{0.86\textwidth}
 all but $o_{A_0}(L^2)$ of the retained collision pairs lie on graph pieces
 whose matrix $G\in\GL_2(\bQ)\setminus\cK$ satisfies
 \[
  I(G)\le(\log L)^5\qquad\text{and}\qquad h(G)\le10(1+|\det G|)\le10(1+I(G)).
 \]
 \end{minipage}
\end{equation}

\section{Summation over the graphs and proof of the main theorem}
\label{sec:sum}
Proposition~\ref{prop:fixed} bounds the pairs on a single graph with no
uniformity in $G$, while the reduction \eqref{eq:initialgraphs} leaves up to
$(\log L)^{O(1)}$ graphs. We now sort the graphs by their index into
dyadic bands and show that each band contributes a summable amount.

\subsection{Candidates in a band}
For $j\ge1$ put $Q_j:=2^j$ and let $\mathcal G_j$ be the set of
$G\in\GL_2(\bQ)\setminus\cK$ with
\[
 Q_j<I(G)\le2Q_j\qquad\text{and}\qquad h(G)\le10(1+I(G)).
\]
We call $\mathcal G_j$ the \emph{band} $j$; it does not depend on $L$. For
$G\in\mathcal G_j$ we have $q(G)\le I_{\rm in}(G)\le2Q_j$ by
Lemma~\ref{lem:indices}(b) and $h(G)\le30Q_j$, so the integral matrix
$\mathbf A=q(G)G$ has entries of absolute value at most $60Q_j^2$. Hence
\begin{equation}\label{eq:candidates}
 |\mathcal G_j|\le CQ_j^9 .
\end{equation}

For $G=\mathbf A/q\in\mathcal G_j$ the \emph{graph plane}
$W_G:=\{(x,Gx):x\in\bR^2\}\subset\bR^4$ has a basis consisting of the
integral vectors
\begin{equation}\label{eq:graphbasis}
 b_i(G):=(qe_i,\mathbf Ae_i)\ (i=1,2),\qquad|b_i(G)|\le R_j:=CQ_j^2 .
\end{equation}
If $G\ne G'$ are in $\mathcal G_j$ and $W_G+W_{G'}$ is three-dimensional,
then its primitive integral normal vector $\nu$ is a divisor, in $\bZ^4$,
of the exterior product of three independent vectors among
$b_1(G),b_2(G),b_1(G'),b_2(G')$, so
\begin{equation}\label{eq:normal-band}
 |\nu|\le M(j):=CQ_j^6 .
\end{equation}

\subsection{One excision for all bands}
Fix a constant $B_1\ge1$ with
\begin{equation}\label{eq:B1}
 \kappa B_1\ge C_{\mathrm{sep}}+1 ,
\end{equation}
and for $j\ge1$ put
\[
 K_{\mathrm c}(j):=j^3,\qquad K_{\mathrm f}(j):=\lceil B_1j^3\rceil .
\]
Let $j_0$ be a large integer, to be chosen at the end, and let
$j_{\max}:=\lceil5\log_2\log L\rceil$, so that every matrix $G$ allowed
by the reduction \eqref{eq:initialgraphs} with $I(G)>2^{j_0}$ lies in a band
$\mathcal G_j$ with $j_0\le j\le j_{\max}$.

For every $j$ with $j_0\le j\le j_{\max}$ we
perform the $(M(j),K_{\mathrm c}(j))$-excision of Definition~\ref{def:excision} and
we excise the rays of the fan $\mathcal F_{K_{\mathrm f}(j)}$; the condition
$K_{\mathrm c}(j)\ge C_{\mathrm{exc}}\log(2+M(j))$ follows from $j^3\ge C_{\mathrm{exc}}(6j\log2+C)$
and holds when $j_0$ is large.

From now on a vector is called \emph{retained}
if it is retained in the sense of \S\ref{sec:graphs} and is not
excised by any of these band excisions, and \emph{deleted} otherwise. For
each $j$, the levels $K_{\mathrm c}(j),K_{\mathrm f}(j)$ and the
$j$-th excision do not depend on $L$; the range $j_0\le j\le j_{\max}$ does.

\begin{lemma}\label{lem:band-deletion}
The following statements hold.
\begin{enumerate}
\item The band excisions delete at most $CL^2/j_0+C\,L(\log\log L)^3+C(\log\log L)^7$
primitive vectors of $\sect$ with $N\le L$, with $C$ independent of $j_0$.
\item If $v$ is retained, $\gamma$ is a supporting functional at $v$,
$j_0\le j\le j_{\max}$, and $\beta$ is an integral form with
$0<|\beta|\le M(j)$, then $\angle(\gamma,\{\beta,-\beta\})\ge ce^{-C_{\mathrm{sep}}j^3}$.
\item Lemma~\ref{lem:ranktwo}(b) and the dichotomy of
\S\ref{sec:pieces} remain valid for the retained collision pairs in
the new sense: in every sector pair of the original fine fan
$\mathcal F_{H_{\mathrm f}}$ they form a subset
of a degenerate piece or of a graph piece, with the same matrix $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:excision}(b) with $\log(2+M(j))\le Cj$ and
$K_{\mathrm c}(j)=j^3$, the $j$-th excision deletes at most
$C(j^{-2}L^2+Lj^2+j^6)$ vectors, and the rays of $\mathcal F_{K_{\mathrm f}(j)}$
carry at most $CK_{\mathrm f}(j)^2\le Cj^6$ primitive vectors. Summing over
$j_0\le j\le j_{\max}$ gives the bound, since $\sum_{j\ge j_0}j^{-2}\le2/j_0$.
(b) is Lemma~\ref{lem:excision}(c) for the $(M(j),K_{\mathrm c}(j))$-excision.
(c) Removing vectors can only shrink the set of collision pairs in a
sector pair, hence the span of their collision vectors.
\end{proof}

\subsection{A population estimate}
\begin{lemma}\label{lem:population}
Let $V$ be a finite set of integral vectors in the disc $|x|\le R$, and let
$D_V:=\max_{v,v'\in V}|\det(v,v')|$. If $D_V>0$ then
\begin{equation}\label{eq:population}
 |V|\le4D_V+CR+C .
\end{equation}
If $D_V=0$ and all vectors of $V$ are primitive, then $|V|\le2$.
\end{lemma}

\begin{proof}
Let $v_1,v_2\in V$ attain the maximum $D_V>0$. For $v\in V$ write
$v=xv_1+yv_2$; then $|x|D_V=|\det(v,v_2)|\le D_V$ and
$|y|D_V=|\det(v_1,v)|\le D_V$, so $|x|,|y|\le1$. Thus $V$ lies in the
parallelogram $\{xv_1+yv_2:|x|,|y|\le1\}$, of area $4D_V$ and perimeter
$O(R)$, and the unit squares centred at the points of $V$ are disjoint and
lie within distance $1$ of it; this gives \eqref{eq:population}. If
$D_V=0$, all vectors of $V$ lie on one line through the origin, which
contains at most two primitive vectors.
\end{proof}

\subsection{At most one large band piece in a sector pair}
Fix a band $j$ with $j_0\le j\le j_{\max}$ and an ordered pair
$(\Sigma,\Sigma')$ of Farey sectors of level $K_{\mathrm f}(j)$. For
$G\in\mathcal G_j$ let
\[
 \mathcal P_G(\Sigma,\Sigma'):=\{v\in\Sigma:\ v\text{ and }Gv\text{ are retained},\
 Gv\in\Sigma',\ N(v)=N(Gv)\le L\}
\]
and $P_G(\Sigma,\Sigma'):=|\mathcal P_G(\Sigma,\Sigma')|$. We call the
set of pairs $(v,Gv)$ with $v\in\mathcal P_G(\Sigma,\Sigma')$ the
\emph{band piece} $(G,\Sigma,\Sigma')$, and $P_G(\Sigma,\Sigma')$ its
\emph{population}; we write $P_G$ when the sector pair is fixed. (Here retained
vectors are primitive vectors of $\sect$ by definition.)

The band piece is
\emph{large} if $P_G\ge L^2/Q_j^{20}$ and \emph{small} otherwise. Since
$Q_j\le2^{j_{\max}}\le2(\log L)^5$, the threshold satisfies
\begin{equation}\label{eq:threshold}
 \frac{L^2}{Q_j^{20}}\ge\frac{L^2}{2^{20}(\log L)^{100}} ,
\end{equation}
so that $L=o(L^2/Q_j^{20})$ as $L\to\infty$, uniformly in $j$.

\begin{lemma}\label{lem:onegraph}
If $j_0$ is sufficiently large (depending only on $N$) and $L$ is
sufficiently large, then for every $j$ with $j_0\le j\le j_{\max}$ and every
ordered sector pair $(\Sigma,\Sigma')$ of level $K_{\mathrm f}(j)$, at most one
$G\in\mathcal G_j$ has a large band piece $(G,\Sigma,\Sigma')$.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:ranktwo}, let $\lambda_\Sigma$ and
$\lambda_{\Sigma'}$ be inward supporting functionals at boundary vectors of
$\Sigma$ and $\Sigma'$, $\ell:=(\lambda_\Sigma,-\lambda_{\Sigma'})$, and
$\eta_j:=CLe^{-\kappa K_{\mathrm f}(j)}$; then \eqref{eq:eta} holds at level $K_{\mathrm f}(j)$,
that is, $|N(v)-\lambda_\Sigma(v)|\le\eta_j$ for $v\in\Sigma$ with $N(v)\le L$,
and similarly in $\Sigma'$.

\emph{A large band piece pins down $\ell$ on its graph plane.} Let
$(G,\Sigma,\Sigma')$ be large and $V:=\mathcal P_G(\Sigma,\Sigma')$, a set
of $P_G\ge L^2/Q_j^{20}$ primitive vectors in the disc $|x|\le CL$. By
Lemma~\ref{lem:population} and \eqref{eq:threshold}, $D_V\ge P_G/8$ for
large $L$, so there are $v_1,v_2\in V$ with
$|\det(v_1,v_2)|\ge L^2/(8Q_j^{20})$.

Consider the linear form
$\theta_G:=\lambda_\Sigma-\lambda_{\Sigma'}\circ G$ on $\bR^2$, so that
$\ell(x,Gx)=\theta_G(x)$. For $v\in V$, $N(v)=N(Gv)$ gives
$|\theta_G(v)|\le2\eta_j$. Expressing $\theta_G$ in the basis dual to
$(v_1,v_2)$, whose elements have norm at most
$CL/|\det(v_1,v_2)|\le CQ_j^{20}/L$, we get $|\theta_G|\le CQ_j^{20}e^{-\kappa K_{\mathrm f}(j)}$,
and therefore, since $|x|\le|(x,Gx)|$,
\begin{equation}\label{eq:planeerror}
 |\ell(z)|\le\varepsilon_j|z|\quad(z\in W_G),\qquad
 \varepsilon_j:=CQ_j^{20}e^{-\kappa K_{\mathrm f}(j)} .
\end{equation}

\emph{Two large band pieces are impossible.} Suppose $G\ne G'$ in $\mathcal G_j$ both have
large band pieces in $(\Sigma,\Sigma')$, and let $W:=W_G+W_{G'}$, of dimension
$d\in\{3,4\}$. Choose $d$ linearly independent vectors $y_1,\dots,y_d$
among the basis vectors \eqref{eq:graphbasis} of $W_G$ and $W_{G'}$; each
has norm at most $R_j=CQ_j^2$ and lies in $W_G$ or in $W_{G'}$. Their
$d$-dimensional volume is at least $1$, being the square root of a
positive integer (the Gram determinant). For $z\in W$ write
$z=\sum c_iy_i$; Cramer's rule gives $|c_i|\le|z|R_j^{d-1}$, and
\eqref{eq:planeerror} gives $|\ell(y_i)|\le\varepsilon_jR_j$. Hence
\begin{equation}\label{eq:spanerror}
 |\ell(z)|\le d\,\varepsilon_jR_j^d\,|z|\le\varepsilon_j'|z|\quad(z\in W),\qquad
 \varepsilon_j':=CQ_j^{28}e^{-\kappa K_{\mathrm f}(j)}=C\,2^{28j}e^{-\kappa\lceil B_1j^3\rceil}.
\end{equation}
The quantity $\varepsilon_j'$ does not depend on $L$, and it tends to $0$ as $j\to\infty$.

If $d=4$, then $W=\bR^4$ and \eqref{eq:spanerror} gives $|\ell|\le\varepsilon_j'$,
which contradicts $|\ell|\ge c$ once $j_0$ is large.

If $d=3$, let $\nu=(\alpha,\beta)$ be the primitive integral normal of
$W$; by \eqref{eq:normal-band}, $|\nu|\le M(j)$. Exactly as in the proof
of Lemma~\ref{lem:ranktwo}, \eqref{eq:spanerror} shows that the angle
between $\ell$ and the line $\bR\nu$ is $O(\varepsilon_j')$, hence that
$\beta\ne0$ and $\angle(\lambda_{\Sigma'},\{\beta,-\beta\})\le C\varepsilon_j'$
for $j_0$ large.

Let $w:=Gv_1\in\Sigma'$, which is retained since
$v_1\in\mathcal P_G(\Sigma,\Sigma')$, and let $\gamma$ be a supporting
functional at $w$. By Proposition~\ref{prop:turn}(b),
$|\gamma-\lambda_{\Sigma'}|\le Ce^{-\kappa K_{\mathrm f}(j)}\le C\varepsilon_j'$, so
$\angle(\gamma,\{\beta,-\beta\})\le C\varepsilon_j'$.

But $\beta$ is a nonzero
integral form of size at most $M(j)$ and $w$ is retained, so
Lemma~\ref{lem:band-deletion}(b) gives $\angle(\gamma,\{\beta,-\beta\})\ge ce^{-C_{\mathrm{sep}}j^3}$.
Therefore
\[
 ce^{-C_{\mathrm{sep}}j^3}\le C\,2^{28j}e^{-\kappa B_1j^3},\qquad\text{that is,}\qquad
 e^{(\kappa B_1-C_{\mathrm{sep}})j^3}\le C\,2^{28j},
\]
which is false for $j\ge j_0$ when $j_0$ is large, by the choice
\eqref{eq:B1} of $B_1$.
\end{proof}

\subsection{The tails}
Fix $j$ with $j_0\le j\le j_{\max}$. The fan of level $K_{\mathrm f}(j)$ has at most
$CK_{\mathrm f}(j)^2\le Cj^6$ sectors, hence at most $Cj^{12}$ ordered sector pairs.
By Lemma~\ref{lem:band-deletion}(c) and the reduction \eqref{eq:initialgraphs}, every
retained collision pair lying on a graph piece with matrix
$G\in\mathcal G_j$ lies in the band piece $(G,\Sigma,\Sigma')$ for the sector pair
$(\Sigma,\Sigma')$ of level $K_{\mathrm f}(j)$ containing it (its members are
retained, hence not on the rays of $\mathcal F_{K_{\mathrm f}(j)}$). We bound the sum
of all populations of band $j$.

The small band pieces contribute, by the bound \eqref{eq:candidates} on
$|\mathcal G_j|$, at most
\[
 |\mathcal G_j|\cdot Cj^{12}\cdot\frac{L^2}{Q_j^{20}}\le CL^2j^{12}2^{-11j}.
\]

By Lemma~\ref{lem:onegraph} there is at most one large band piece in
each sector pair. A large band piece $(G,\Sigma,\Sigma')$ contains two pairs with
independent first members (Lemma~\ref{lem:population}, as in the proof of
Lemma~\ref{lem:onegraph}), and all its pairs $(v,Gv)$ satisfy
$|v|,|Gv|\le CL$; so by Lemma~\ref{lem:indices}(a) its population is at most
$CL^2/I(G)\le CL^2/Q_j$. The large band pieces therefore contribute at most
$Cj^{12}L^2/Q_j=CL^2j^{12}2^{-j}$. Summing over the bands gives
\begin{equation}\label{eq:tail}
 \sum_{j_0\le j\le j_{\max}}\ \sum_{G\in\mathcal G_j}\ \sum_{(\Sigma,\Sigma')}P_G(\Sigma,\Sigma')
 \le CL^2\,\tau(j_0),\qquad
 \tau(j_0):=\sum_{j\ge j_0}j^{12}\bigl(2^{-11j}+2^{-j}\bigr),
\end{equation}
and $\tau(j_0)\to0$ as $j_0\to\infty$.

Finally, the matrices allowed by the reduction \eqref{eq:initialgraphs} with
$I(G)\le2^{j_0}$ have $q(G)\le2^{j_0}$ and $h(G)\le10(1+2^{j_0})$, so they
form a finite set $\mathcal G_{\le j_0}$ of matrices in
$\GL_2(\bQ)\setminus\cK$, independent of $L$. For each $G\in\mathcal G_{\le j_0}$
the retained collision pairs on graph pieces with matrix $G$ are among the
pairs $(v,Gv)$ with $v,Gv$ primitive and $N(v)=N(Gv)\le L$, whose number is
$o_G(L^2)$ by Proposition~\ref{prop:fixed}. Hence
\begin{equation}\label{eq:reserved}
 \#\{\text{retained collision pairs on graph pieces with }G\in\mathcal G_{\le j_0}\}
 =o_{j_0}(L^2).
\end{equation}

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}
The proof bounds $T(X)-D(X)$ by the number of deleted vectors plus the
number of retained collision pairs, and bounds both by the results of
\S\ref{sec:graphs} and~\ref{sec:sum}.

Let $L=2\arcosh(3X/2)$ and
\[
 \mathcal V_L:=\bZ^2_\prim\cap\sect\cap L\ball,\qquad
 r_m:=\#\{v\in\mathcal V_L:\ m(v)=m\}\quad(m\ge1).
\]
By Lemma~\ref{lem:dictionary}(c), the sorted Markoff triples with maximum
at most $X$ correspond bijectively to the vectors of $\mathcal V_L$, the
maximum of the triple being the label of the vector; so
$T(X)=|\mathcal V_L|$, $D(X)=|m(\mathcal V_L)|$, and
\[
 E_L:=T(X)-D(X)=\sum_{m\in m(\mathcal V_L)}(r_m-1).
\]

For $\mathcal V\subset\mathcal V_L$ put $E(\mathcal V):=|\mathcal V|-|m(\mathcal V)|$,
so that $E_L=E(\mathcal V_L)$. Removing one vector from $\mathcal V$ lowers
$|\mathcal V|$ by one and $|m(\mathcal V)|$ by at most one, hence lowers
$E(\mathcal V)$ by at most one. For the set $\mathcal V_{\rm ret}$ of
retained vectors, a label of multiplicity $r\ge2$ in $\mathcal V_{\rm ret}$
contributes $r-1\le r(r-1)$ to $E(\mathcal V_{\rm ret})$, and $r(r-1)$ is the
number of retained collision pairs with that label. Therefore
\[
 E_L\le E(\mathcal V_{\rm ret})+\#\{\text{deleted vectors}\}
 \le\#\{\text{deleted vectors}\}+\#\{\text{retained collision pairs}\}.
\]

Fix $A_0$ large and $j_0$ large; $B_0$ is then determined by \eqref{eq:B0}. By
Lemma~\ref{lem:ranktwo}(a) and Lemma~\ref{lem:band-deletion}(a), the number
of deleted vectors is at most
\[
 \frac{C}{A_0}L^2+\frac{C}{j_0}L^2+o_{A_0}(L^2),
\]
with $C$ independent of $A_0$ and $j_0$. The retained collision pairs are
counted by the reduction \eqref{eq:initialgraphs} (the exceptional $o_{A_0}(L^2)$ pairs),
\eqref{eq:tail} and \eqref{eq:reserved}. Altogether,
\[
 \limsup_{L\to\infty}\frac{E_L}{L^2}\le\frac C{A_0}+\frac C{j_0}+C\tau(j_0).
\]
The left-hand side does not depend on $A_0$ or $j_0$; letting
$j_0\to\infty$ and then $A_0\to\infty$ gives $E_L=o(L^2)$.

Since $L=2\arcosh(3X/2)\sim2\log X$, this says $T(X)-D(X)=o(\log^2X)$. By
the count \eqref{eq:Tlength} of Lemma~\ref{lem:dictionary}(d), $T(X)=|\mathcal V_L|\sim c_NL^2$, so $D(X)\sim T(X)$. A non-unique
Markoff number $m\le X$ has $r_m\ge2$ and contributes at least $1$ to
$E_L$, so $D_2(X)\le E_L=o(L^2)$, and $D_2(X)/D(X)\to0$. \qed

\section{Concluding remarks}\label{sec:remarks}

\subsection*{Quantitative refinements}
Theorem~\ref{thm:main} leaves open the rate at which $D_2(X)/D(X)$ tends
to zero. A rate would follow from a quantitative form of the proof: an
explicit decay of
\[
 \mu_Y\bigl(F\equiv0\pmod{3^n}\bigr)\longrightarrow0
\]
in the proof of Proposition~\ref{prop:fixed}, together with an explicit error term in
Theorem~\ref{thm:cuspcount}, both uniformly over the finite family
$\mathcal G_{\le j_0}$, and a choice of the parameters $A_0$ and $j_0$ as
functions of $L$.

The uniqueness conjecture asks for the pointwise
statement that no collision pair exists. The zero-one law
(Lemma~\ref{lem:zeroone}) permits finitely many zeros of the trace
difference $F$ along each orbit of the $3$-adic flows, and the excision of
\S\ref{sec:excision} removes directions rather than individual
pairs; the pointwise question therefore requires an additional mechanism.

\subsection*{The role of the prime $3$}
The $3$-adic analysis uses the base point $o=(1,1,1)$ of the
Markoff surface $a^2+b^2+c^2=3abc$, on which the $3$-adic unit points form eight
residue balls that are analytically isomorphic to $\bZ_3^2$. Poonen's
theorem requires a congruence to the identity modulo a power of $3$ with
exponent greater than $1/2$; in the normalized coordinates of
Lemma~\ref{lem:interpolation} the congruence is $g(x)\equiv x\pmod3$,
with exponent $1$, which is why fixation modulo $9$ suffices for
interpolation.
The prime $3$ is convenient because the scaled traces of all primitive
classes are integral and the base point is the unit point $(1,1,1)$, so
that the whole orbit of the base point lies in the eight residue balls on
which the analytic coordinates are defined.

\subsection*{Relation to strong approximation}
The finite spaces used in \S\ref{sec:fixed} are the quotients
$Y(3^n)$ of the orbit closures of the paired action, which are transitive
by construction; this transitivity supplies the compatible uniform
measures of Lemma~\ref{lem:zeroone}. Strong approximation, as studied by
Bourgain, Gamburd and Sarnak~\cite{BGS} and by the author~\cite{Chen}, concerns
the orbits of the Nielsen group on the full set of points of the Markoff
surface over finite fields. In the present argument, the reduction to
rational graphs of \S\ref{sec:graphs}--\ref{sec:sum} and the
cusp-orbit asymptotic of Theorem~\ref{thm:cuspcount} convert the
measures $\mu_Y$ into the count of lattice points $v$ with $N(v)\le L$.

The Markoff graphs modulo $p$ are connected for every prime
$p>3.448\cdot10^{392}$, by Eddy, Fuchs, Litman, Martin and
Tripeny~\cite{EFLMT} using~\cites{BGS,Chen}, and for every prime $p<10^6$,
by a computation of Brown~\cite{Brown}. For $p>3$, Bourgain, Gamburd and
Sarnak~\cite{BGS2}*{Theorem 4} state that connectivity modulo $p$ implies
minimality of the action on the $p$-adic integral points that are nonzero
modulo $p$, and defer the proof to a sequel. Jang~\cite{Jang} gives another
proof, by $p$-adic analytic flows as in \S\ref{sec:interpolation}, and
extends it to further surfaces $x^2+y^2+z^2=xyz+D$. Cantat and
Jang~\cite{CantatJang} study orbit closures and stationary measures of
automorphism groups of affine surfaces over $p$-adic fields, including the
Markoff-type cubic surfaces~\cite{CantatJang}*{\S8}.

\end{document}